\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,xcolor}
\usepackage[a4paper,margin=29mm,headheight=14pt]{geometry}
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[colorlinks=true,linkcolor=red,citecolor=red,urlcolor=black,breaklinks=true]{hyperref}
\usepackage{bookmark}
\usepackage[noabbrev]{cleveref}
\usepackage{aliascnt}
\setlist[enumerate]{label=\textup{(\roman*)},itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\counterwithout{equation}{section}
\newcommand{\namedtheorem}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\namedtheorem{proposition}{Proposition}
\namedtheorem{corollary}{Corollary}
\namedtheorem{lemma}{Lemma}
\theoremstyle{remark}
\namedtheorem{remark}{Remark}
\namedtheorem{example}{Example}
\crefname{lemma}{lemma}{lemmas}
\crefname{proposition}{proposition}{propositions}
\crefname{corollary}{corollary}{corollaries}
\crefname{example}{example}{examples}
\crefname{remark}{remark}{remarks}
\newcommand{\A}{\mathbf A}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\af}{\mathbf A_f}
\newcommand{\bbQ}{\overline{\Q}_2}
\newcommand{\bF}{\overline{\F}}
\newcommand{\br}{\overline r}
\newcommand{\cG}{\mathcal G}
\newcommand{\cO}{\mathcal O}
\newcommand{\coset}{\mathcal E}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\ct}{\operatorname{Ct}}
\newcommand{\cU}{\mathcal U}
\newcommand{\dd}{\mathrm d}
\newcommand{\dF}{\dd_0 F}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\dT}{\dd_0 T}
\newcommand{\dy}{\mathbf F_2}
\newcommand{\End}{\operatorname{End}}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbf F}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\frA}{\mathfrak a}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\G}{\mathbf G}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Gz}{G_{K,\Sigma}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\htg}{\operatorname{ht}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\m}{\mathfrak m}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\ms}{M_\cO}
\newcommand{\pA}{\mathcal A}
\newcommand{\pB}{\mathcal B}
\newcommand{\pC}{\mathcal C}
\newcommand{\pD}{\mathcal D}
\newcommand{\pI}{\mathcal I}
\newcommand{\pp}{\mathfrak p}
\newcommand{\ppx}{\mathfrak x}
\newcommand{\ppy}{\mathfrak y}
\newcommand{\Q}{\mathbf Q}
\newcommand{\qq}{\mathfrak q}
\newcommand{\RC}{\operatorname{rec}}
\newcommand{\Rloc}{R^{\loc}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Z}{\mathbf Z}

\title[Automorphy lifting at two]{Automorphy lifting at two\\
  without cyclotomic residual irreducibility}
\author[L. V. Dieulefait]{Luis V. Dieulefait}
\address[Luis V. Dieulefait]{Departament de Matem\`atiques i Inform\`atica, Universitat de Barcelona, 08007 Barcelona, Spain, and Centre de Recerca Matem\`atica (CRM), 08193 Bellaterra, Spain}
\author[N. Freitas]{Nuno Freitas}
\address[Nuno Freitas]{Instituto de Ciencias Matem\'aticas (ICMAT--CSIC), 28049 Madrid, Spain}
\hypersetup{
  pdftitle={Automorphy lifting at two without cyclotomic residual irreducibility},
  pdfauthor={Luis V. Dieulefait and Nuno Freitas},
  pdfsubject={Automorphy lifting and polarized Galois representations},
  pdfkeywords={Automorphy lifting, Taylor--Wiles primes, Selmer groups, polarized representations}
}
\subjclass[2020]{Primary 11F80. Secondary 11F33, 11F70, 11R34}
\keywords{Automorphy lifting, Taylor--Wiles primes, polarized deformations,
adjoint Selmer groups, unitary groups}

\begin{document}
\pdfbookmark[0]{Automorphy lifting at two without cyclotomic residual irreducibility}{title}
\begin{abstract}
We prove an automorphy lifting theorem for polarized $2$-adic
representations over CM fields. The residual representation may
become reducible over the cyclotomic extension. We use auxiliary
primes with trivial residual Frobenius and determine how the dual
Selmer classes invisible at these primes enter the deformation
equations. We apply the theorem to symplectic representations over
totally real fields whose reductions are induced from CM characters.
\end{abstract}
\maketitle

\section{Introduction}\label{lifting:statement}

We study automorphy lifting for polarized $2$-adic representations
over a CM field $F$ whose absolutely irreducible reduction may
become reducible over $F(\zeta_{2^\infty})$. For instance, in the
four-dimensional irreducible representation of the affine group
of $\F_5$, if the quotient of order four is cyclotomic, the
cyclotomic kernel acts by translations. The four character lines
give four independent invariants of the residual adjoint.

We take auxiliary primes with trivial residual Frobenius. Among
the dual Selmer classes invisible at these primes we restrict only
the scalar classes. The image of the invisible classes in the
cohomology of the projective Lie algebra can have arbitrarily large dimension
(Proposition~\ref{lifting:many}).

\subsection{The lifting criterion}

Let $K$ be a totally real field of degree $h$ and
$F/K$ a totally imaginary quadratic extension unramified
at all finite places. Let $\eta$ be its quadratic character.
The degree $h$ is automatically even, by evaluating
the id\`ele class character $\eta$ on $-1$. Choose a
finite set $S$ of finite places of $K$, all split
in $F$, containing all places over two. Choose a place
$\tilde v$ of $F$ above every $v\in S$. Write
$\Sigma=S\cup S_\infty$, $s=|S|$, and $G_{K,U}$ for the
Galois group unramified outside a set $U$ containing the
infinite places.

We use the polarized conventions of \cite[\S2]{Tho}.
Take $n\ge2$ and let $\eps$ be the $2$-adic cyclotomic
character, of Hodge--Tate weight $-1$. Put
\[
  \chi=\eps^{1-n}\eta^n,\qquad
  \cG_n=(\GL_n\times\G_m)\rtimes\langle\jmath\rangle,
  \qquad
  \jmath(A,\mu)\jmath^{-1}=(\mu\,{}^t A^{-1},\mu),
  \quad \jmath^2=1 .
\]
Here $\nu((A,\mu)\jmath^b)=(-1)^b\mu$.
A polarized prolongation $r$ to $G_K$ has multiplier
$\nu r=\chi$, has preimage $G_F$ of the identity component,
and has the specified matrix factor on $G_F$. Write $\ad r$
for the action on the Lie algebra of the fixed-multiplier
kernel. On the other component this involves negative
transpose. Let $E/\Q_2$ be a sufficiently large finite
extension with integers $\cO$, uniformizer $\varpi$ and
residue field $k$. Fix an isomorphism $\bbQ\simeq\mathbf C$.

Let $\br:\Gz\to\cG_n(k)$ be a residual prolongation,
absolutely irreducible in its matrix factor on $G_F$.
Put
\[
 M=\ad\br=\Mat_n(k),\qquad I=I_n,\qquad
 H_*=\ker(\br,\eps)\subset G_F,\qquad
 \Omega=G_K/H_* .
\]
Use the invariant pairing $\tr(XY)$ on $M$. The identity
$I$ is fixed in characteristic two. Let $a_0\ge1$ be
maximal such that $\eps\eta\equiv1\bmod 2^{a_0}$ and put
\[
                  \delta=\frac{\eps\eta-1}{2^{a_0}}\pmod2 .
\]
This nonzero additive character factors through $\Omega$
and is zero on real decomposition groups. Our residual
condition is
\begin{equation}\label{lifting:scalar}
 \left\{\xi\in\Hom_{\rm cont}(\Omega,k)\ \middle|\
       [\xi I]|_{G_{K_v}}=0\text{ in } H^1(K_v,M)
                         \text{ for every }v\mid\infty\right\}= k\delta .
\end{equation}

By Proposition~\ref{lifting:easy}, condition \eqref{lifting:scalar}
forces $F\subseteq K(\zeta_{2^\infty})$.

\begin{theorem}\label{lifting:main}
Suppose \eqref{lifting:scalar} holds.
Let $X,Y:G_F\to\GL_n(\cO)$ admit polarized prolongations
$r_x,r_y$ lifting $\br$, unramified outside $\Sigma$.
Assume the following.
\begin{enumerate}
\item At the chosen places over two, $X,Y$ are crystalline
with the same regular labelled Hodge--Tate weights. They lie
on common geometric irreducible components of the framed
crystalline lifting rings with two inverted, in bases
compatible with the residual identification.
\item At each other $v\in S$ the points lie on a common
geometric component of the unrestricted framed local
lifting ring with two inverted. For $\omega=x,y$ one has
\[
            H^0(F_{\tilde v},(\ad r_\omega)^\vee(1))=0 .
\]
\item $X$ comes from a regular algebraic cuspidal
automorphic representation of $\GL_n(\A_F)$ of unitary
type, unramified outside the places above the odd members
of $S$.
\item For the full polarized adjoint, $H^1_f(K,\ad r_y)=0$.
\item On $H_*$ both representations are absolutely
irreducible. For each, the elements mapping to matrices
with $n$ distinct eigenvalues are dense in $H_*$.
\end{enumerate}
Then $Y$ is automorphic over $F$, of regular algebraic
cuspidal unitary type.
\end{theorem}

Unitary type means conjugate self-dual with the polarization
of \cite[\S4.1]{NT}. We use the finite local conditions of
Bloch and Kato \cite{BK}. By (v) both images over
$F(\zeta_{2^\infty})$ are enormous \cite[Definition~2.23]{NT}.
Indeed the regular elements of $H_*$ span $\Mat_n(E)$ in each
representation by density and Burnside's theorem. So do their
spectral projectors, and trace is a perfect pairing. We may
split all characteristic polynomials over one finite extension
since a local field has only finitely many extensions of bounded
degree.

Thus \cite[Theorem~5.2]{NT} gives (iv) at $x$. It gives (iv) at $y$
as well if $Y$ becomes automorphic of unitary type over a CM
extension with the indicated polarization and enormous image over
its cyclotomic extension. Restriction preserves the finite
conditions and is injective by corestriction.

\subsection{Checking the scalar condition}

Let $K_\infty=K(\zeta_{2^\infty})$ and let $R_0$ be
the field cut out by $\br$. Since $K$ is totally real,
$\Gal(K_\infty/K)=\{\pm1\}\times\Z_2$ with complex
conjugation in the first factor. Write $K_j$ for the
fixed field of $\{1\}\times2^j\Z_2$ and choose $j\ge0$
with $R_0\cap K_\infty\subset K_j$.

\begin{proposition}\label{lifting:easy}
Condition \eqref{lifting:scalar} holds precisely when
there is just one quadratic extension of $K$ in
$R_0K_{j+1}$ split at every real place where the
symmetric form of $\br$ is nonalternating. In this case
$F\subset K_\infty$.

In particular it suffices that the image of
$G_{K_\infty}$ under $\br$ have no quotient of order two and
that at least one of the real forms be nonalternating.
\end{proposition}
\begin{proof}
At a real conjugation $c$ the adjoint acts by the
adjoint involution of the symmetric form. The bilinear
form attached to $(c-1)A$ is alternating for every $A$.
If the original form is alternating, take for $A$ the
projection onto one of two complementary Lagrangian
subspaces along the other. Then $(c-1)A=I$. Thus the
local condition on $\xi$ is exactly $\xi(c)=0$ at the
nonalternating places.

In $\Omega=\Gal(R_0K_\infty/K)$ the subgroup fixing
$R_0K_{j+1}$ consists of the squares in the subgroup
fixing $R_0K_j$, by the choice of $j$. Every additive
character therefore factors through the indicated finite
extension. Taking a binary basis of $k$ reduces the
dimension calculation to quadratic extensions. The first
real quadratic layer of $K_\infty$ always qualifies, as
does the character $\delta$. If $F$ were outside the
tower, the third quadratic field in $F K(i)/K$ would
give another totally real one. Finally, if the image on $G_{K_\infty}$
has no quotient of order two, all additive characters
factor through $\eps$. Vanishing at one conjugation
then leaves precisely the character of the first real
quadratic layer, up to scalar.
\end{proof}

\subsection{An application over totally real fields}

For example, let $Y$ be a finitely ramified regular symplectic
representation of even dimension $n$ and multiplier $\eps^{1-n}$
over a totally real field, potentially crystalline at two with
finite inertia at all odd places. Suppose its reduction is induced
from a character of a cyclic CM extension of degree $n$ and the
image over that extension contains a matrix of prime order greater
than $n$ with distinct eigenvalues. By Theorem~\ref{ind:main},
automorphy over a totally real Galois extension implies automorphy
over the original field. The theorem also treats more general
spectra and soluble inducing groups.

A congruence after automorphic induction gives the comparison
representation. At odd places a distinguished inertia line rules
out nontrivial systems of blocks. At two we preserve contacts of
the Hodge and Newton polygons. Only this application uses
\cite[Theorem~1.2]{DF}.

\subsection{Structure of the proof}

The old tangent spaces vanish in characteristic zero by
\cite{NT}. Using the deformation theory of \cite{Tho}, we add
ramification at two sets of primes. At $\pA$ regular limiting
Frobenius controls the linear conditions on inertia. At $\pB$
the limit is the identity and we need the quadratic terms. The determinant accounts for the scalar class
(\S\ref{lifting:correction}). Reciprocity gives the polar forms.
Matching two places for each of $n+1$ projectors cancels the squares.
Their conjugates give the rank needed to construct two arcs with
a common reduction (\S\S\ref{lifting:pairs}--\ref{lifting:bridge}).

After forgetting frames we propagate automorphic support along
the common component. We remove the level at $\pB$ away from
the discriminant locus, specialize to $y$ and remove the level
at $\pA$ (\S\S\ref{lifting:supportsection}--\ref{lifting:levels}).

\section{Deformation rings and the dual Selmer group}\label{lifting:problems}

\subsection{The initial problem}
We allow rescaling of the pairing in strict equivalence
\cite[Definition~2.7]{Tho}. A polarization scaled to have nonzero
reduction remains perfect by irreducibility. Thus identification
on $G_F$ identifies the residual prolongations by Schur's lemma
\cite[Lemmas~2.1--2.5]{Tho}.

For small level add a split odd place to $S$. At a simultaneously
regular $g\in H_*$ the product $\prod_{i\ne j}(\alpha_i-\eps(g)\alpha_j)$
is nonzero for both spectra since $\eps(g)=1$. By continuity and
Chebotarev both products remain nonzero at some split unramified
Frobenius, where the diagonal factors are also nonzero. This
gives (ii) by trace duality, since the smooth unramified quotient
parametrized by Frobenius contains both points.

Let $R$ be the unframed ring for deformations of $\br$
with multiplier $\chi$, unramified outside $\Sigma$,
crystalline with the specified weights at the chosen
dyadic places and unrestricted at the other places in
$\Sigma$. Let $x,y:R\to\cO$ be the given points. Use
$\omega=x,y$ to index them and write $\rho_\omega$ for
the matrix factor on $G_F$.

\begin{lemma}\label{lifting:old}
At each of $x,y$ the tangent space of $R[1/2]$
over $E$ vanishes.
\end{lemma}
\begin{proof}
The tangent space injects into $H^1(K,\ad r_\omega)$.
Indeed a derivation can be scaled into $\cO$ in a power series
presentation, and infinitesimal rescaling is a coboundary after
inverting two. A trivial class fixes all traces on $G_F$, which
generate the ring \cite[Lemmas~2.4--2.5]{Tho}.

At two the resulting self-extension is crystalline by
\cite[Theorem~1.2.2]{Kis10} applied to the dual numbers with trivial
inertial type. At each odd $v\in S$, duality and (ii) give $h^2=0$,
so the local Euler characteristic formula gives $h^1=h^0$, the
dimension of unramified cohomology. Thus the image lies in
$H^1_f(K,\ad r_\omega)=0$ by \S\ref{lifting:statement}.
\end{proof}

\subsection{Local factors and framing}
At $v\in S$ use $\tilde v$ to identify the local problem with
a matrix problem. Take the reduced closure of the common
component, enlarging $E$ as necessary.

On inertia the universal determinant equals that of $r_x$. At
two their ratio at a characteristic-zero point is crystalline
of weight zero, hence unramified. Such points are dense. Indeed
extend $\varpi a$, for any nonzero $a$ in the local domain, to a
system of parameters. Modulo the remaining parameters a
one-dimensional minimal prime gives a domain finite over $\cO$
in which $\varpi a$ survives. At odd places the ratio kills
principal units since the reduction kernel is pro-two. On each
remaining unit it is a root of unity, hence constant on the component.

The generic fibres are smooth at both points by
\cite[Theorem~3.3.8]{Kis} as in \cite[\S1.4]{BLGGT} at two, and
by local duality and (ii) elsewhere. In the completed tensor product
over $\cO$ vary one factor at a time between the two tuples. Each
step has irreducible image and each junction is smooth by the
description of its completion as a completed tensor product over
$E$. Hence one component contains both tuples. Write $\Rloc$
for its reduced closure, a complete local domain.

\begin{lemma}\label{lifting:odd}
Condition \textup{(ii)} holds at an odd place if inertia
factors in both lifts through a common finite quotient of
odd order and the residual inertia representation is
multiplicity-free over $\bar k$.
\end{lemma}
\begin{proof}
The framed quotient imposing this factorization is
formally smooth. Indeed an action of the finite group
lifts over every small extension, uniquely up to strict
conjugation, since its first and second cohomology vanish
by averaging. Lift Frobenius arbitrarily and correct its
conjugation on inertia by the same uniqueness. We can
take the kernel of the common quotient stable under
Frobenius by using the intersection of the two kernels.
The quotient is a power series domain, so both points
lie on a common component. After extension of scalars the
inertia centralizer has a basis of projectors onto the
distinct constituents, lifted from the residual ones by
semisimplicity and the same averaging argument. Frobenius
permutes them. Its eigenvalues on this centralizer are
roots of unity, which proves the other assertion of (ii)
by the trace pairing.
\end{proof}

Take $q$ auxiliary places $Q_N$, with $q$ fixed and $N\ge3$,
satisfying
\begin{equation}\label{lifting:aux}
 v\notin S,\qquad v\text{ split in }F,\qquad
 \mathrm{N}(v)=\#k(v)\equiv1\bmod 2^N,\qquad
                       \br(\Frob_v)=1 .
\end{equation}
Use geometric Frobenius. Allow unrestricted ramification at
$Q_N$ in the problem of $R$ to obtain $R_N$. Add $S$-framings,
then base change to $\Rloc$ to obtain $R_N^{\fr}$. Thus we
impose the chosen components only after framing. The relative
closed fibre fixes the local representations at their residual values.

A frame $\alpha_v\in\widehat{\cG}_n^0$ gives the restriction
$\alpha_v^{-1}r|_v\alpha_v$. Simultaneous strict change
$(r,\alpha_v)\mapsto(grg^{-1},g\alpha_v)$ gives a unique
representative with frame one at a fixed place of $S$. At $x,y$
use the given representatives with all frames one.

\subsection{Classes invisible at the auxiliary places}\label{lifting:dualclass}

Define
\[
 L=\ker\left(H^1(\Gz,M(1))\longrightarrow
              \bigoplus_{v\mid\infty}H^1(K_v,M(1))\right),
\]
\[
 L_*=\ker\big(L\longrightarrow\Hom(H_*,M)\big),
 \quad \mathcal W=(L/L_*)^\vee .
\]
The twist is trivial in characteristic two. On $H_*$
coboundaries are zero, so classes in $L_*$ are inflated
from $\Omega$. Set
\[
   t_*=\dim L_*,\qquad w=\dim \mathcal W,\qquad
   e_*=\dim (M/kI)^{G_K}.
\]

\begin{lemma}\label{lifting:kernel}
One has $e_*\in\{0,1\}$. It equals one precisely when
$[\delta I]=0$, in which case there is a matrix $D_\delta$ with
\begin{equation}\label{lifting:D}
                       gD_\delta-D_\delta=\delta(g)I\qquad(g\in G_K).
\end{equation}
The image of $L_*$ in $H^1(G_K,M/kI)$ has dimension
$u=t_*-1+e_*$.
\end{lemma}
\begin{proof}
Since $M^{G_K}=kI$, the connecting map embeds $(M/kI)^{G_K}$
in $\Hom_{\rm cont}(\Omega,k)$. Indeed the class of $X$ maps to
$g\mapsto gX-X\in kI$, which vanishes on $H_*$ since this group
acts trivially on $M$. By
\eqref{lifting:scalar} the image lies in $k\delta$ and contains
$\delta$ exactly when \eqref{lifting:D} holds. The kernel on $L_*$
consists of scalar classes trivial on $H_*$ and locally trivial at
infinity, hence is $k[\delta I]$ of dimension $1-e_*$.
\end{proof}

Choose cocycles $\psi_1,\ldots,\psi_u$ in $L_*$
whose images give a basis of this projective image.
Let $\Delta$ be a finite quotient of $\Omega$ recording
$\br$, $\delta$ and all these cocycles. Write
\[
   P=\dy[\Delta],\qquad
   \sigma:P\longrightarrow\End_k(M),\qquad
             \Big(\sum a_g g\Big)^\dagger=\sum a_g g^{-1}.
\]
Thus $\sigma(a^\dagger)$ is adjoint to $\sigma(a)$
for trace. For $1\le d\le u$, set
\begin{equation}\label{lifting:deft}
  \sigma'_d(g)X=[\psi_d(g),\sigma(g)X],\qquad [A,B]=AB-BA ,
\end{equation}
extending by linearity to $P$. The cocycle rule says
$\sigma+\epsilon\sigma'_d$ is a representation over
$k[\epsilon]/(\epsilon^2)$. This uses the Lie algebra
action also on the component of $\jmath$.
Although $M$ is defined over $k$, the use of the binary
group algebra will let us prescribe its elements by
products of conjugate inertia generators.

\subsection{How many classes can be invisible?}

\begin{proposition}\label{lifting:many}
For each odd $m\ge3$ there are residual prolongations
satisfying \eqref{lifting:scalar} with
$n=2m$, $e_*=0$ and $u=m-2$.
\end{proposition}
\begin{proof}
Take $K=\Q(\sqrt7)$ and $F=K(i)$. This CM extension
is unramified at finite places and split above two
since $-7$ is a square in $\Q_2$. We first construct
a totally real Galois extension $P_1/K$ with group
\[
  H=V\rtimes C_m,\qquad
  V=\left\{(v_j)_{j\in\Z/m}\in\dy^m:\ \sum_j v_j=0\right\},
\]
where $C_m$ shifts the indices. Its natural action on
$m$ pairs uses $v_j$ to interchange the members of
pair $j$.

Take a totally real cyclic $L/K$ of degree $m$ in
$K(\zeta_l)$ for a prime $l\equiv1\bmod 4m$. In $L$
choose a totally positive generator $a$ of a prime
above a place of $K$ split completely in $LF$. Such
a prime exists by Chebotarev applied also to the
normal closure of the narrow Hilbert class field of
$L$. Let $a_j$ be the cyclically ordered conjugates.
Choose $b_j$ with $b_j^2=a_j/a_{j+1}$ and $\prod_j b_j=1$,
and put $P_1=L(b_0,\ldots,b_{m-1})$. Valuations at the conjugate primes
show that the product relation is the only relation among
the square classes. Thus $[P_1:L]=2^{m-1}$, and the sign changes
$b_j\mapsto(-1)^{v_j}b_j$ identify $\Gal(P_1/L)$ with $V$.
The shift $b_j\mapsto b_{j+1}$ respects the product relation
and lifts the generator of $\Gal(L/K)$ with order $m$.
Every finite place of $K$ ramified in $P_1$ splits in $F$.
Indeed the only possibilities are the chosen split place,
the places over two and those over $l$, where $i\in\Q_l$
since $l\equiv1\bmod 4$. Moreover
$P_1\cap K_\infty=K$ since $H$ has no quotient of
order two. Indeed the shift has no invariants in
$V^\vee$ for odd $m$.

Set $N=LF(\sqrt{a_0/a_1})$. Choose a place split
completely in $P_1F/K$ and in the normal closure over
$K$ of the extension of $N$ obtained by adjoining
$\zeta_3$ and cube roots of its units. At one prime
of $N$ above it a cubic residue character kills the
units. It therefore extends to a character of the
ray class group of three-power order, by divisibility
of the group of all three-power roots in $\bar k$.
Divide by the conjugate under complex conjugation
$c$ to get a character $\theta$ with $\theta^c=\theta^{-1}$.

Induce $\theta$ from $N$ to $F$ over a sufficiently
large residue field. On $G_{P_1F}$ the $2m$ characters
are distinct by their disjoint ramification above the
last chosen split place. This gives absolute
irreducibility. Conjugate duality follows by induction
and its pairing is diagonal on these lines. Indeed
any real conjugation fixes $P_1$ and takes each
character to its inverse. The pairing is therefore
symmetric and nonalternating. This gives $\br$ with
the required real forms and split ramification.

The induced permutation action is faithful on $H$.
Hence $\Omega$ maps onto $H\times\Gal(K_\infty/K)$
with odd diagonal kernel. The characters remain
distinct on the kernel since $K_\infty/F$ is pro-two.
The kernel invariants in $M$ are exactly the diagonal
permutation module. By averaging and Shapiro's lemma,
\[
 H^1(\Omega,M)=
 \Hom_{\rm cont}\bigl(V_0\times\{\pm1\}\times\Z_2,k\bigr),
             \qquad V_0=\{v\in V:v_0=0\}.
\]
All additive characters of $\Omega$ factor through
$\eps$, so \eqref{lifting:scalar} holds by
Proposition~\ref{lifting:easy} and its proof. The
real condition removes just the sign coordinate.
Indeed a real conjugation acts trivially on the
permutation module and its value is a constant
diagonal, nonzero for the sign class. The last
coordinate gives $[\delta I]\ne0$. Thus $e_*=0$
and $u=\dim_{\dy}V_0=m-2$ by Lemma~\ref{lifting:kernel}.
\end{proof}

This example concerns the residual hypotheses. In the
displayed permutation model the extra cocycles can be
written down explicitly. For $1\le d\le m-2$ put
$v_{j+d}$ on both entries of pair $j$ for $v\in V$,
with zero value on the shift and cyclotomic factors.
Equivariance gives the cocycle rule, and evaluation at
the first pair gives the $m-2$ independent coordinates
of $V_0$.

\subsection{Relative presentations}\label{lifting:global}

For now suppose the Frobenius evaluations on $L$ at
$Q_N$ have common kernel $L_*$. Choose a minimal
relative presentation
\begin{equation}\label{lifting:pres}
 C=\Rloc[[Z_1,\ldots,Z_g]]\twoheadrightarrow R_N^{\fr},
 \qquad J_N=\ker,\qquad
 g=n^2q+s-\binom n2h+t_*-2 .
\end{equation}
Here and below minimality means
$J_N\subset\m_{\Rloc}C+(Z)^2$.
We explain the count, including the duality that will
be used to bound the number of equations.

Write $G_N=G_{K,\Sigma\cup Q_N}$. For the relative
deformation complex of \cite[\S2.2]{Tho} the second
cohomology $\mathcal H^2_N$ is represented by pairs
$(e,(b_v))$ with
\[
 e\in Z^2(G_N,M),\qquad \partial b_v=e|_v
                                   \quad(v\in\Sigma\cup Q_N).
\]
We divide by global boundaries with their local restrictions,
by local coboundaries at $S$ and by arbitrary local
one-cocycles at $Q_N$ and infinity. At $S$ the extra
infinitesimal rescaling of the pairing has zero coboundary,
since the places split. In particular this is
compactly supported $H^2$ modulo the images of local
$H^1$ at $Q_N$ and infinity. The use of complete cochains
at real places gives the same description in this degree.
By compact support duality, using the trace pairing, its
dual is
\begin{equation}\label{lifting:pt}
 \ker\left(H^1(G_N,M(1))\longrightarrow
       \bigoplus_{v\in Q_N\cup S_\infty}H^1(K_v,M(1))\right)=L_* .
\end{equation}
Indeed local triviality at $Q_N$ first gives an old
class, and then imposes precisely the Frobenius tests.
For the cochain pairing and duality see
\cite[II, Propositions~2.5, 2.6, 2.9 and Corollary~3.3]{Mil}.
The $k$-valued pairing gives the usual binary pairing
after applying the field trace.

The local cocycle dimensions are $2n^2$ at $Q_N$ (independent
Frobenius and tame inertia matrices) and $n(n+1)/2$ at infinity
(variation of a symmetric matrix). Hence by
\cite[Corollary~2.14 and Lemma~2.17(i)]{Tho}
\[
 \chi_{\rm rel}=1-s-q(2n^2-n^2)-h\big(n(n+1)/2-n^2\big)
             =1-s-n^2q+\binom n2 h .
\]
Framing kills degree zero. Degrees two and three have dimensions
$t_*$ and $1$ by \eqref{lifting:pt}, $M^{G_K}=kI$ and
\cite[Lemma~2.15]{Tho}. Thus $g=t_*-1-\chi_{\rm rel}$ by
\cite[Lemma~2.12]{Tho}. Without auxiliary places the dimension is
$g-n^2q+w$.

For $v\in Q_N$ lift universal Frobenius and a pro-two tame
generator to $F_v,T_v\in\GL_n(C)$. Both reduce to the identity.
Only the pro-two part of tame inertia can act, so
\begin{equation}\label{lifting:tame}
 H_N=\big(\text{entries of }F_vT_vF_v^{-1}
                  T_v^{-\mathrm{N}(v)^{-1}}-I\ \text{for }v\in Q_N\big)
           \ \subset J_N .
\end{equation}
Write $\dd_0$ for the relative differential at the
closed point.

\begin{lemma}\label{lifting:lin}
The image of $\dT:k^g\to M^q$ is cut out by the $w$
independent conditions
\[
          \sum_{v\in Q_N}\tr(\phi(\Frob_v)X_v)=0
                                      \qquad(\phi\in L).
\]
\end{lemma}
\begin{proof}
Pair a relative tangent cocycle with $\phi$ by global
reciprocity. At $S$ the former is a coboundary and at
infinity the latter is locally trivial. The remaining
local pairings give exactly the displayed sum, by the
unramified and tame coordinates. The kernel of $\dT$
is the old relative tangent space, since killing every
$T_v-I$ gives the old ring. The dimension calculation
therefore gives equality.
\end{proof}

\section{The scalar class and the determinant}\label{lifting:correction}

If $[\delta I]\ne0$ it removes one obstruction. If $[\delta I]=0$
it gives a relation among the tame equations. Both assertions
follow from the same determinant identity. Write $\m=\m_C$ and,
when $e_*=1$, fix an integral lift $\widetilde D_\delta$ of
$D_\delta$ in \eqref{lifting:D}.

\begin{theorem}\label{lifting:rel}
For $\ell\ge3$ and $N\ge a_0+\ell$ one has
\begin{equation}\label{lifting:bound}
  \dim_k J_N/\big(\m J_N+H_N+(J_N\cap\m^\ell)\big)\le u .
\end{equation}
If $e_*=1$ one has in addition
\begin{equation}\label{lifting:depend}
           \sum_{v\in Q_N}\tr(\widetilde D_\delta[F_v,T_v])
                                     \in\m J_N+\m^\ell .
\end{equation}
\end{theorem}

\subsection{The obstruction space}
Work with the small extension
\[
  B'=C/(\m J_N+\m^\ell)\longrightarrow
                   B=C/(J_N+\m^\ell),\qquad \mathcal K=\ker(B'\to B).
\]
Thus $\m\mathcal K=0$. Lift the universal point over $B$
as a continuous set map $\widehat r$ on $G_N$, preserving
the multiplier. Its multiplication defect is a cocycle
$e\in Z^2(G_N,M\otimes_k\mathcal K)$ given by
\[
       1+e(g,h)=\widehat r(g)\widehat r(h)\widehat r(gh)^{-1}
\]
in the matrix factor. At $S$ take actual homomorphisms
$r_v$ over $B'$ by using the framed local points over $C$
and lifting the frame changes. At real places lift the
symmetric pairing matrix, possible since $\chi(c)=-1$.
For $v\in\Sigma$ write
$\widehat r|_v=(1+b_v)r_v$, so that $e|_v=\partial b_v$.

At $v\in Q_N$ evaluate the extension class on the tame relation
\eqref{lifting:tame}. Successive squaring shows that the kernel of
reduction over $B'$ has exponent dividing $2^\ell$. Hence
$\mathrm N(v)^{-1}$ acts as one, and the relation gives
$[F_v,T_v]$ in $M\otimes_k\mathcal K$, since right multiplication
by $F_v^{-1}T_v^{-1}$ acts trivially there.

In each binary coordinate this evaluation is the local invariant.
Indeed the bottom map factors through the pro-two tame quotient,
and evaluation on its defining relation is independent of the
lifts of the generators since the action is trivial and
$\mathrm N(v)$ is odd. The cup product of the unramified and tame
basis characters evaluates to one on the relation and has nonzero
invariant by reciprocity. It thus generates the one-dimensional
$H^2$ both before and after inflation.

Let $\mathcal H\subset\mathcal K$ be the image of $H_N$.
Over $B'/\mathcal H$ the tame relations hold, so the two
generators at each $v\in Q_N$ give a local lift. Its difference
from the set lift supplies $b_v$. Applying functionals to this
single relative cocycle gives a linear map
\begin{equation}\label{lifting:inject}
           (\mathcal K/\mathcal H)^\vee
                    \lhook\joinrel\longrightarrow\mathcal H^2_N .
\end{equation}
It is injective. Otherwise in the pushout along a nonzero
functional in its kernel we could correct the set lift by a
global cochain and adjust the frames at $S$ to obtain a lift
over $\Rloc$. The resulting map from $C/J_N$ to the pushout
would change only the $Z$-coordinates of the given map from $C$,
by elements of the small kernel. Since
$J_N\subset\m_{\Rloc}C+(Z)^2$, both maps agree on $J_N$,
contradicting its surjection onto the small kernel.

\subsection{A primitive from a ratio of determinants}
In additive notation for roots of unity,
\begin{equation}\label{lifting:kummer}
            \kappa(g)=\frac{\eps(g)\eta(g)-1}{2^{a_0}}
                                   \pmod {2^\ell}
\end{equation}
is a cocycle in $\mu_{2^\ell}\otimes\eta$ lifting $\delta$.
It vanishes at infinity and, by the norm congruence, at $Q_N$.
At $v\in S$ we have $\eta|_v=1$, so $\zeta_{2^{a_0}}\in K_v$
and $\kappa|_v$ is its Kummer cocycle, using $\zeta_{2^{a_0+\ell}}$
as root.

Write $U=1+\m_{B'}$ additively with action by $\eta$, and embed
$\mathcal K$ by $z\mapsto1+z$. For the first matrix factors $A(g),A_x(g)$
of $\widehat r,r_x$ over $B'$ the determinant ratio
$\widehat d(g)=\det A(g)/\det A_x(g)$ lies in $U$ and satisfies
\begin{equation}\label{lifting:def}
                           \partial\widehat d=\tr e .
\end{equation}
Indeed on the other component the second determinant is inverted
and the multiplier factors cancel.

Extend a binary linear functional $l:\mathcal K\to\dy$ to
$l':U\to\Z/2^\ell$ via $1\mapsto2^{\ell-1}$, using divisibility
of $\Q_2/\Z_2$ and the exponent bound on $U$. Twist the target
by $\eta$ for equivariance. With $d_v$ defined using $r_v$ in
place of $\widehat r$, the two-cochain
$Z_l=\kappa\cup l'(\widehat d)$ with values in $\mu_{2^\ell}$
satisfies
\begin{align}
  \partial Z_l&=-\delta\cup l(\tr e),\label{lifting:prim}\\
  Z_l|_v&=\kappa|_v\cup l'(d_v)+\delta|_v\cup l(\tr b_v)
                                     \qquad(v\in\Sigma).\label{lifting:localprim}
\end{align}
The first local term has zero invariant. At infinity $\kappa=0$,
and at $S$ the determinant identity makes $d_v$ unramified,
so it pairs trivially with the Kummer class of a unit.

\subsection{The two consequences}
\begin{proof}[Proof of Theorem~\ref{lifting:rel}]
Suppose $e_*=0$. Pair the image of $p$ in \eqref{lifting:inject}
with $[\delta I]\ne0$ in \eqref{lifting:pt}. Compose $p$ with
any binary linear functional on $k$ to obtain $l$. The compactly
supported cup product has global term $\delta\cup l(\tr e)$
and local primitives $\delta|_v\cup l(\tr b_v)$, zero at $Q_N$.
Include the coefficients into $\mu_{2^\ell}$, preserving the trace
to $\Q/\Z$ by compatibility with the maps to $\G_m$. Adding
the boundary of $(Z_l,0)$ cancels the global term and all binary
local terms by \eqref{lifting:prim}--\eqref{lifting:localprim}.
The remaining local invariants vanish, so their sum is zero.
Thus the image is orthogonal to $[\delta I]$ and has dimension
at most $t_*-1=u$.

Suppose now $e_*=1$. The bound $t_*=u$ already follows
from \eqref{lifting:inject}. Use the full kernel
$\mathcal K$ and an arbitrary $l$. By \eqref{lifting:D}
and invariance of trace, every cochain $b$ with values in
$M\otimes\mathcal K$ satisfies
\[
 \partial l(\tr(D_\delta b))=
               l(\tr(D_\delta\,\partial b))+\delta\cup l(\tr b).
\]
It follows from \eqref{lifting:prim} that
$l(\tr(D_\delta e))+Z_l$ is a global two-cocycle. At $\Sigma$
its invariant is zero by \eqref{lifting:localprim}
and the same formula with $b_v$. At $Q_N$ only the
first term remains and has invariant
$l(\tr(D_\delta[F_v,T_v]))$ in $\tfrac12\Z/\Z$. Sum over the
places by global reciprocity and vary $l$. This proves
\eqref{lifting:depend}.
\end{proof}

\subsection{The framed limit}\label{lifting:limit}

Fix a nonprincipal ultrafilter $\cU$ on $N$ and order the
$q$ places. At each precision $C/\m^\ell$ take the value selected
by $\cU$ in the finite set of possibilities, then pass to the
inverse limit. This gives limits $J,F_i,T_i$ of $J_N,F_v,T_v$.
The selected ideals reduce onto one another. Since the norms
tend to one, \eqref{lifting:tame} gives the limiting ideal
\[
        H=([F_i,T_i]:i\in Q)\subset J ,
\]
where each matrix denotes its entries.

\begin{corollary}\label{lifting:omit}
The ideal $J$ is generated by $H$ and at most $u$
more elements. When $e_*=1$, for any such generating
list $\Psi_1,\ldots,\Psi_u$ (allowing zeros) we have
an identity
\[
 \sum_{i\in Q}\tr\big((\widetilde D_\delta+E_i)[F_i,T_i]\big)
                  +\sum_{d=1}^u h_d\Psi_d=0,
 \qquad E_i\in\Mat_n(\m),\quad h_d\in\m .
\]
\end{corollary}
\begin{proof}
Modulo $\m^\ell$ the ideals $\m J_N$ stabilize to $\m J$ along
$\cU$. Since $J\cap\m^\ell\subseteq\m J$ for large $\ell$ by
Artin--Rees, \eqref{lifting:bound} and Nakayama give the generators.
For $e_*=1$ the limiting trace sum belongs to the closed ideal
$\m J$ by \eqref{lifting:depend}. Expanding in these generators
and using the trace pairing gives the identity.
\end{proof}

\section{Prescribing inertia and Frobenius}\label{lifting:pairs}

Write $Q=\pA\sqcup\pB$, $a=|\pA|$, $b=|\pB|$, $q=a+b$ and
$\ms=\Mat_n(\cO)$. We choose $\pB$ first. Its inertia generators
prescribe differences of Frobenius values at pairs in $\pA$.
Reciprocity gives control in the opposite direction. We pass to
the limit only after the selection in \S\ref{lifting:quadratic}.

\subsection{Finite quotients}
Choose $m=m(N)\to\infty$ with $m+1<N$. Let $\Delta_m$ be the
finite quotient of $\Gz$ recording $\Delta$, both prolongations
and $\eps$ modulo $2^{m+1}$. Use the left regular module and
the two adjoints
\[
 P_m=(\Z/2^m)[\Delta_m],\qquad
 M_{\omega,m}=\ad r_\omega\bmod 2^m\quad(\omega=x,y).
\]
For each of these modules $U$ record cocycles generating
$H^1(\Gz,U^\vee(1))$, where $U^\vee=\Hom(U,\Q_2/\Z_2)$.
By finiteness we may choose one finite quotient of $\Gz$
recording these cocycles, $\Delta_m$, representatives of a
basis of $L$ and $\eps\bmod 2^N$. Call this the old quotient.

Choose prolongations in Chebotarev to realize specified
geometric Frobenius elements. Fix compatible roots of unity and
corresponding pro-two tame generators $\tau_j$ at the new places.

\begin{lemma}\label{lifting:poitou}
The following cocycles may be chosen locally coboundaries
at $\Sigma$ and unramified outside $\Sigma$ and the
places indicated.
\begin{enumerate}
\item At a place $j\in\pB$ with Frobenius trivial in
the old quotient there is a $P_m$-valued cocycle
$\widetilde b_j$ with inertia value $1_{P_m}$.
\item At a pair $(i,i')$ in $\pA$ with the same
Frobenius $g_i$ in the old quotient, represented by
an element of $H_*$, there is an $M_{\omega,m}$-valued
cocycle with inertia values $U,-U$ for any $U$
commuting with $\rho_\omega(g_i)$ modulo $2^m$.
\end{enumerate}
\end{lemma}
\begin{proof}
Keep the zero local condition at $\Sigma$, including the real
places, and relax the unramified condition at the new primes.
By Poitou--Tate duality \cite[Chapter~I, Theorem~4.10]{Mil},
the image in the sum of local quotients is the annihilator of
the old dual classes. Indeed the local quotient by unramified
cohomology identifies with the Frobenius invariants of $U(-1)$
by inflation--restriction. The pairing with an unramified dual
class evaluates its Frobenius value on the inertia value, up to
a common sign, by the cup product formula for a uniformizer.
The twists are trivial at this precision. The evaluations vanish
in (i) and cancel in (ii).
\end{proof}

\subsection{The places with trivial limiting Frobenius}
For each $j\in\pB$ take trivial Frobenius in the old quotient.
Choose $\widetilde b_j$ as above with local primitives at $S$,
write $b_j$ for its reduction to $P$ and put
\[
                 a_{j\ell}=b_\ell(\Frob_j)\qquad(j,\ell\in\pB),
\]
fixing Frobenius lifts even on the diagonal. When choosing $j$
we may prescribe all $a_{j\ell}$ for earlier $\ell$. Indeed
$\tau_\ell$ is trivial in the old quotient and has value $1_P$
under $b_\ell$, zero under the other earlier cocycles. These
cocycles are additive on the old kernel. Conjugates of
$\tau_\ell$ give all basis elements of $P$, so apply Chebotarev
to a product of them in the quotient recording these cocycles
and the old data.

\begin{lemma}\label{lifting:rec}
For all $j,\ell\in\pB$ one has $a_{\ell j}=a_{j\ell}^\dagger$.
\end{lemma}
\begin{proof}
Pair $b_j$ with $b_\ell u$ for arbitrary $u\in P$ by
the invariant pairing $[1](x^\dagger y)$, with $[1]$
denoting the identity coefficient. By reciprocity the
sum of the local invariants is zero. Only the two cross
terms between unramified and tame coordinates contribute.
Indeed the self-pairings of the coordinate characters
vanish since $-1$ is a square at each auxiliary place.
We obtain
\[
                  [1](a_{j\ell}u)=[1](a_{\ell j}^\dagger u).
\]
For $j=\ell$ both cross terms occur at the same place.
Varying $u$ gives the assertion.
\end{proof}

\subsection{Differences of Frobenius values}

Call $g\in H_*$ simultaneously regular if both $\rho_\omega(g)$
have distinct eigenvalues. For such a $g$ and $J'\subseteq\pB$
choose a list of fresh places in $\pA$. In the quotient recording
the old data and all $\widetilde b_\ell$, prescribe $g$ at one
reference place $i'$ and $\tau_jg$ at one partner $i$ for each
$j\in J'$. Put $j(i)=j$ and $g_i=g_{i'}=g$. All these places
satisfy \eqref{lifting:aux}. Each pair satisfies
Lemma~\ref{lifting:poitou}(ii), even with the shared reference.
In the limit
\begin{equation}\label{lifting:ga}
               F_{i,\omega}=F_{i',\omega}=\rho_\omega(g_i).
\end{equation}
Moreover at the finite stage the cocycle rule gives
\begin{equation}\label{lifting:diff}
 \widetilde b_\ell(\Frob_i)-\widetilde b_\ell(\Frob_{i'})
                  =\delta_{\ell,j(i)}1_{P_m}\quad\text{in }P_m .
\end{equation}

\begin{lemma}\label{lifting:opposite}
The cocycle $c$ of Lemma~\ref{lifting:poitou}(ii)
satisfies
\[
                 c(\Frob_\ell)=\delta_{\ell,j(i)} U
                              \qquad(\ell\in\pB).
\]
\end{lemma}
\begin{proof}
For $\xi\in M_{\omega,m}^\vee(1)$ take the equivariant
map $P_m\to M_{\omega,m}^\vee(1)$ sending $1$ to $\xi$.
Pair $c$ with the image of $\widetilde b_\ell$ by global
duality. At $\ell$ the contribution is evaluation of $\xi$
on $c(\Frob_\ell)$. At the pair the order of the unramified
and tame factors is reversed, so the contribution is
minus the evaluation of the image of \eqref{lifting:diff}
on $U$. These formulas use the same common sign and
identification of roots of unity as in
Lemma~\ref{lifting:poitou}. All other terms are zero.
The result follows since $\xi$ is arbitrary.
\end{proof}

\subsection{Two choices of Frobenius}

Fix one simultaneously regular $g$. At both points complete a
basis of its centralizer to a basis of $\Mat_n(E)$ using
$\rho_\omega(g')$ for simultaneously regular $g'\in H_*$, by
Theorem~\ref{lifting:main}(v) and Burnside's theorem. Each centralizer has dimension
$n$ and each new matrix belongs to its own centralizer.
Thus $\nu_0=1+2(n^2-n)$ lists with $J'=\pB$ suffice for the
centralizers to span at both points. Use fresh places even for
repeated elements.

For the second choice put $V=k^n$ and $G=\br(G_F)$ in its
matrix representation. We choose $0\ne v\in V$ such that
\[
  A\in\End_k(V),\qquad A(gv)\in k g v\quad(g\in G)
                        \quad\Longrightarrow\quad A\in kI .
\]
We may work over $\bar k$ and make a single finite extension
of $k$ at the outset, with $|k|>2$ if $n$ is even.

Indeed $Gv$ spans $V$ for $v\ne0$ by irreducibility. The
algebra preserving every orbit line is diagonal in an orbit
basis and normalized by $G$. If it is
nonscalar, its simultaneous eigenspaces give a nontrivial direct
sum decomposition permuted transitively by $G$, with $v$ in one
summand. There are only finitely many such summands. For if $W$
is one with stabilizer $H$, then $V=\Ind_H^G W$ is irreducible,
so $W$ is simple and $\dim\Hom_H(W,V)=1$ by Frobenius reciprocity
and Schur's lemma. Each $H$ has only finitely many possible
isomorphism classes among the composition factors of $V|_H$,
each with at most one such image. Choose $v\ne0$ outside these
proper subspaces.

Choose a basis $w_1,\ldots,w_n$ of $V^*$ with $w_jv=1$.
Take their sum, replacing the coefficient of $w_1$ by any
$\beta\in k\setminus\{0,1\}$ if $n$ is even. Divide by the nonzero
sum of the coefficients to obtain $w_{n+1}$ with $w_{n+1}v=1$.
Any $n$ rows are independent since every coefficient is nonzero.
The $G$-conjugates of the projectors $\mathcal E_1=\{v w_j:1\le j\le n+1\}$
span $M$ since for each $g$ they span $(gv)V^*$ and $Gv$ spans $V$.

Choose $w$ pairs of data $(g_i,P_i)$ with $g_i\in H_*$
simultaneously regular and $P_i\in\mathcal E_1$ so that
\begin{equation}\label{lifting:tests}
                 \phi\longmapsto\tr(\phi(g_i)P_i)
\end{equation}
form a basis of $\mathcal W$. Indeed on $H_*$ a cocycle $\phi$
representing an element of $L$ is an equivariant homomorphism.
For $s\in G_F$ we have
$\tr(\phi(s^{-1}g s)P_i)=\tr(\phi(g)\sigma(s)P_i)$,
and conjugating $g$ preserves simultaneous regularity. By density and the trace pairing the common kernel
is $L_*$. For each test take a list with one partner indexed
by a place carrying its projector in \S\ref{lifting:quadratic}.
The Frobenius evaluations then have kernel $L_*$ as required
in \S\ref{lifting:global}.

\subsection{Integral tangent sections}
For $X=(X_j)_{j\in\pB}$ in $M^{\pB}$ set
\begin{equation}\label{lifting:link}
          (A X)_j=\sum_\ell \sigma(a_{j\ell})X_\ell,\qquad
          (A'_d X)_j=\sum_\ell\sigma'_d(a_{j\ell})X_\ell ,
\end{equation}
using the labels at the given stage, or their limits in the finite
set $P$.

\begin{proposition}\label{lifting:sections}
The data above give the following three properties.
\begin{enumerate}
\item There are $\cO$-linear sections
$L_\omega:\ms^{\pB}\to\cO^g$ of the relative
tangent maps to inertia at $\pB$, zero on inertia
at $\pA$. They have a common reduction $L_0$
in the same relative coordinates.
One has
\[
  \dd_0 F_j L_0(X)=(A X)_j,\qquad
   (\dd_0 F_i-\dd_0 F_{i'})L_0(X)
                   =X_{j(i)} .
\]
\item For each pair there is a relative tangent
vector $B_{i,\omega}\in\varpi\cO^g$ with inertia differentials
$F_{i,\omega}-I,-(F_{i',\omega}-I)$ on that pair and zero
on every other auxiliary inertia.
\item With $\omega=x$ or $y$, after inverting two, the
map from the tangent space to the matrices
$(\dd F_j,\dd T_j)_{j\in\pB}$ is onto.
\end{enumerate}
\end{proposition}
\begin{proof}
For (i) send $1\in P_m$ equivariantly to each desired matrix in
$M_{\omega,m}$. Applying these maps to $\widetilde b_j$ and adding
gives a cocycle $c$ with the required inertia. Multiplication by
$1+\epsilon c$ gives a deformation over
$(\cO/2^m)[\epsilon]/(\epsilon^2)$. At $S$ use the images of the fixed local
primitives of the $\widetilde b_j$ to adjust the frames. Both cocycles and frame changes then agree modulo
$\varpi$ at the two points.

For the second assertion use the adjoint cocycle in
Lemma~\ref{lifting:poitou}(ii) with
$U=(\rho_\omega(g_i)-I)/\varpi$, integral by the residual
condition, and then multiply the entire tangent vector
by $\varpi$. For the third assertion use the first $\nu_0$
lists at each $j$, taking $U$ in a basis of each centralizer
over $E$ scaled to be integral. By Lemma~\ref{lifting:opposite}
these tangents vary Frobenius at $j$ arbitrarily over $E$
while fixing inertia on $\pB$ and Frobenius at the other
indices of $\pB$. Now use the first assertion.

Normalize the first frame to one. Infinitesimal conjugation
preserves the derivatives at scalar matrices, hence at all
auxiliary inertia generators, at Frobenius on $\pB$ modulo
$2^m$, and everywhere on $Q$ modulo $\varpi$. In particular
the Frobenius formulas in (i) follow from $a_{j\ell}$ and
\eqref{lifting:diff}. Take limits of the $g$ relative coordinates
at each finite precision. This gives actual tangent vectors
over $\cO$, since each finite quotient of
$\cO[\epsilon]/(\epsilon^2)$ kills a fixed power of the source
maximal ideal and the selected ideals agree at that precision.
\end{proof}

\section{Simultaneous control of the quadratic equations}\label{lifting:quadratic}

At finite precision reciprocity determines the polar forms of the
equations we need. We use pairs of places to cancel the remaining
squares, then add places giving independent derivatives.

\subsection{Polar forms by reciprocity}

\begin{lemma}\label{lifting:polar}
For each $d$ there is an equation in $J_N$ whose
degree-two part in the relative closed fibre, restricted
by $L_0$ to $M^{\pB}$, is a quadratic form $Q_d$
satisfying
\begin{equation}\label{lifting:derpsi}
     Q_d(X+Y)-Q_d(X)-Q_d(Y)
                      =\sum_j\tr((A'_d X)_jY_j).
\end{equation}
\end{lemma}
\begin{proof}
At $\pA$ we use only triviality in $\Delta$. Fix $d$ and put
$\psi=\psi_d$. Define
\[
  \eta_X(g)=\sum_j\sigma(b_j(g))X_j,\qquad
  \beta_X(g)=\sum_j\sigma'_d(b_j(g))X_j .
\]
The cocycle rule for the $b_j$ gives
\[
 \beta_X(gh)=\beta_X(g)+g\beta_X(h)+[\psi(g),g\eta_X(h)] .
\]
Set $\gamma_X(g)=\beta_X(g)+[\eta_X(g),\psi(g)]$.
Expanding the bracket interchanges $\psi$ and $\eta_X$
in the last term. Thus $\psi+\epsilon\gamma_X$ is a
cocycle for the adjoint of the infinitesimal deformation
$(1+\epsilon\eta_X)\br$. This computation includes
the nonidentity component of the polarized group.

At a real place write $b_j(g)=(g-1)b_{j,0}$ and put
$z=\sum_j\sigma(b_{j,0})X_j$, $z'=\sum_j\sigma'_d(b_{j,0})X_j$.
Then $\eta_X=\partial z$ and $\gamma_X=\partial z'+[z,\psi]$.
Conjugation by $1+\epsilon z$ restores the constant adjoint and
takes the cocycle to $\psi+\epsilon\partial z'$, a coboundary
since $[\psi]$ is locally trivial.

Regard the entries of $X,Y\in M^{\pB}$ as indeterminates. Let
$\mathcal L$ be the space of polar forms of the relative
quadratic parts of $J_N$ restricted along $L_0$. Work over
\[
             \mathcal R=k[X,Y]/\big((X)^2,(Y)^2,\mathcal L\big).
\]
Here $(X)$ and $(Y)$ denote the respective ideals of entries.
The only relations of bidegree $(1,1)$ are those in $\mathcal L$.
Sending $\Rloc$ to $k$ and $Z$ to $L_0(X+Y)$ gives a point over
$\mathcal R$, since only these mixed terms can survive.

Retract by setting $Y=0$. Up to strict conjugacy the retracted
representation is $(1+\eta_X)\br$. The difference from it is
an adjoint cocycle with values in the square-zero ideal
$(Y)$. Pair this difference by trace and cup product with
$\psi+\gamma_X$, a cocycle for the same adjoint since $(X)^2=0$.
Apply global reciprocity in bidegree $(1,1)$.

At $S$ the difference is a coboundary by the framing. At infinity
the other factor is locally a coboundary as above. At the auxiliary
places $\psi=0$ since the decomposition groups map trivially to
$\Delta$. Thus only the part of the difference linear in $Y$
and independent of $X$ contributes. Its inertia is zero on $\pA$
and $Y_j$ at $j\in\pB$. The cochain $\gamma_X$ is unramified
there, since the inertia values of $b_j$ are zero or $1_P$ and
$\sigma'_d(1)=0$. Its Frobenius value at $j\in\pB$ is $(A'_dX)_j$.
Consequently the right side of \eqref{lifting:derpsi} vanishes
in $\mathcal R$. It therefore belongs to $\mathcal L$, as required.
\end{proof}

\subsection{The rank calculation}

Let $(U_j)_{j\in\pD}$ be a list of nonzero multiples of members
of $\mathcal E_1$, with every member represented. Put
\[
 \coset=\bigoplus_{j\in\pD}[M,U_j],\qquad
 \lambda((C_j))=
 \begin{cases}
  0 & (e_*=0),\\
  \sum_j\tr(D_\delta C_j)& (e_*=1).
 \end{cases}
\]
If $e_*=1$, vanishing of $\lambda$ would make $D_\delta$ commute
with all $U_j$, hence with their $G_F$-conjugates by
\eqref{lifting:D}. These span $M$, whereas $D_\delta$ is nonscalar. For $a\in P^{\pD}$ put
\[
  m_a=\sum_j\sigma(a_j)U_j,\qquad
  m'_{d,a}=\sum_j\sigma'_d(a_j)U_j .
\]
For a label $p=(i,h)\in\pD\times\Delta$ put
$X_p=\sigma(h)U_i$ and let $e_p\in P^{\pD}$ have entry $h$
at $i$ and zero elsewhere. Choose labels $\mathcal B_0$ giving a
basis of $M$ and let $\mathcal H_0$ consist of the identity and
generators of $\Delta$, acting by $g(i,h)=(i,gh)$.

\begin{lemma}\label{lifting:rank}
Let $p$ run through $\mathcal B_0$ and $p'$ through
$\{(j,1):j\in\pD\}\cup\bigcup_{g\in\mathcal H_0}g\mathcal B_0$.
The vectors
\begin{equation}\label{lifting:rows}
 \left(
  \big([\sigma(a_s^\dagger)m_a,U_s]\big)_{s\in\pD},
  \ \big(\tr(m'_{d,a}m_a)\big)_{1\le d\le u}
 \right),\qquad a=e_p+e_{p'},
\end{equation}
span $\ker\lambda\oplus k^u$ over $k$.
\end{lemma}
\begin{proof}
For $e_*=1$, applying $\lambda$ to the first coordinates gives
$\tr([D_\delta,m_a]m_a)=0$ by \eqref{lifting:D}. Write an annihilator
of the rows using matrices $\Xi_i$ via trace and scalars $c_d$.
For $p=(i,h)$ put
\[
  T_p=\sigma(h)[U_i,\Xi_i]+\sigma'(h)U_i,\qquad
  \sigma'=\sum_d c_d\sigma'_d .
\]
By \eqref{lifting:deft}, $T_p\in[M,X_p]$. Adjointness rewrites
the vanishing on a row as
$\tr((T_p+T_{p'})(X_p+X_{p'}))=0$. Since $\tr(T_pX_p)=0$,
\[
                    \tr(T_pX_{p'})=\tr(X_pT_{p'}).
\]
This holds also for the zero row $p=p'$. Define $\Theta X_p=T_p$
on the basis. Taking $p'$ first in the basis gives self-adjointness,
and then the perfect trace pairing gives $\Theta X_{p'}=T_{p'}$
for every listed $p'$. The product rule
$T_{gp}=\sigma(g)T_p+\sigma'(g)X_p$ gives
\begin{equation}\label{lifting:R}
     \Theta\sigma(g)-\sigma(g)\Theta=\sigma'(g)
\end{equation}
on generators, hence on $\Delta$. Starting with the labels $(i,1)$
therefore gives $\Theta X_p=T_p\in[M,X_p]$ for all labels.

We claim that $\Theta$ is inner. Choose a basis $I,B_1,\ldots,B_{n^2-1}$
of $M$ and write
\[
               \Theta(X)=A_0X+\sum_{r>0} A_r X B_r ,
\]
using $M\otimes M^{\rm op}=\End_k(M)$. Fix $x=gv$ with $g\in G$
and a row $f$ killing $x$. For $w=w_jg^{-1}$ the matrix
$\Theta(xw)$ belongs to $[M,xw]$ by scaling the corresponding
$X_p$. Thus $f\Theta(xw)\in kw$. The map $w\mapsto f\Theta(xw)$
is diagonal in the first $n$ rows and scalar since the last row
has all coordinates nonzero in this basis. Comparing coefficients
gives $fA_r x=0$ for every $r>0$. Hence each such $A_r$ preserves
every orbit line and is scalar by the choice of $v$.
We obtain $\Theta(X)=A_0X+XB$. Its trace vanishes on the spanning
set $X_p$, so $A_0+B=0$.

Thus \eqref{lifting:R} says that
$A_0-\sigma(g)A_0-\sum_d c_d\psi_d(g)$ is scalar for every $g$.
Independence modulo scalars gives $c_d=0$. By
Lemma~\ref{lifting:kernel} the class of $A_0$ modulo scalars
is zero if $e_*=0$ and a multiple of $D_\delta$ otherwise.
Since $[U_i,\Xi_i]=\Theta U_i$, the functional on $\coset$ is
a multiple of $\lambda$. This proves the claim on the span.
\end{proof}

\subsection{Two places for each projector}

For each $P_0\in\mathcal E_1$ choose $|k|^{2(n-1)+u}+1$ candidates
in $\pB$ as in \S\ref{lifting:pairs}. Prescribe zero between groups
and $a_{ji}=a_{ii}$ for $i<j$ in the same group. Then
$a_{ij}=a_{ii}$ by Lemma~\ref{lifting:rec}.

We can fix the quadratic forms on the candidates before choosing
the other places. Allow finite enlargements by further places of
$\pB$ and by places of $\pA$ satisfying \eqref{lifting:aux} and
trivial in $\Delta$, with tests spanning $\mathcal W$. These exist
by \S\ref{lifting:pairs}. Consider the nonempty finite set of
restrictions to the candidates of the tuples $\mathcal Q=(Q_d)_d$
in Lemma~\ref{lifting:polar}.

This set can only shrink. Indeed the relative quadratic relations
are intrinsic, being the kernel of multiplication
$\operatorname{Sym}^2(\mathfrak n/\mathfrak n^2)\to
\mathfrak n^2/\mathfrak n^3$ for the maximal ideal $\mathfrak n$
of the relative closed fibre. They restrict under killing extra
inertia. On the sections the tangent map extends tuples by zero
since we keep the cocycles and local primitives. Thus
\eqref{lifting:derpsi} restricts as well. Choose an enlargement
minimizing the cardinality of the set. Fix a tuple in this set.
It still occurs after every further enlargement.

Write $P_0[i]$ for the tuple supported at $i$ with value $P_0$.
In each group choose $i<j$ with
\begin{equation}\label{lifting:squares}
 \big([\sigma(a_{ii})P_0,P_0],\mathcal Q(P_0[i])\big)
   =\big([\sigma(a_{jj})P_0,P_0],\mathcal Q(P_0[j])\big).
\end{equation}
This is possible since $\dim[M,P_0]=2(n-1)$. Let $\pD$ be the set
of their indices and set $U_i=U_j=P_0$ on each, with zero elsewhere. Then
\begin{equation}\label{lifting:zero}
        [(AU)_j,U_j]=0\quad(j\in\pB),\qquad \mathcal Q(U)=0 .
\end{equation}
Indeed the commutator contributions cancel by \eqref{lifting:squares}.
The polar term inside a pair equals the diagonal polar term by
$a_{ji}=a_{ii}$, hence vanishes. The squares cancel and different
groups are orthogonal.

Now add one fresh place $\ell$ for each row in a basis from
Lemma~\ref{lifting:rank}, prescribing $(a_{\ell j})_{j\in\pD}=a$
and zero on the other earlier indices of $\pB$. Denote these places by $\pC$.
For $\pB=\pD\sqcup\pC$ choose fresh lists in $\pA$ as in
\S\ref{lifting:pairs}, with just one partner per test, indexed by
a member of $\pD$ carrying its projector. Write $\pI$ for the test
pairs. The final counts are
\[
 |\pD|=2(n+1),\qquad b=(2n-1)|\pD|-e_*+u,\qquad
 a=\nu_0(b+1)+2w .
\]
In the union with the minimizing enlargement the chosen tuple
extends. Restrict its equations to the final places. The tests
still span $\mathcal W$, and the tangent argument preserves
\eqref{lifting:derpsi} and \eqref{lifting:zero}. Only the final
indices enter the limit.

For $\ell\in\pC$ let $\Delta_\ell V$ be supported at $\ell$
with value $(AU)_\ell$. For $(i,i')\in\pI$ put $B_i=U_{j(i)}$.
These are the projectors in \eqref{lifting:tests}, and
Proposition~\ref{lifting:sections} gives
\begin{equation}\label{lifting:W}
           (\dF_i-\dF_{i'})L_0 U=B_i
                              \qquad ((i,i')\in\pI).
\end{equation}
\begin{theorem}\label{lifting:finish}
One can choose all the preceding data with fixed
index sets as $N$ tends to infinity. In the limit
\[
       J=(H,\Psi_1,\ldots,\Psi_u),
\]
where the relative quadratic parts of the $\Psi_d$
on $L_0$ are the $Q_d$. At $U$ the derivatives of
the $\pD$-commutators and $\mathcal Q$ in the variations
$\Delta_\ell V$ give a basis of $\ker\lambda\oplus k^u$.
All other commutators have zero derivative on these
variations.
\end{theorem}
\begin{proof}
Order the retained places. Their labels, the tangent maps
and the quadratic forms take values in fixed finite sets,
so are constant on a set in the ultrafilter. On $L_0$ the relative
quadratic terms of the tame equations are the entries
of $[(AV)_j,V_j]$ at $\pB$, zero at $\pA$. Indeed the
norms are one modulo four and all residual matrices
are the identity. In the variation $\Delta_\ell V$ the derivative
on $\pD$ and on $\mathcal Q$ is precisely \eqref{lifting:rows}
for $a=(a_{\ell j})_{j\in\pD}$, by reciprocity and
\eqref{lifting:derpsi}. The derivative at $\ell$ vanishes since
a matrix commutes with itself. All remaining commutator derivatives vanish by
the support of the variation.

Choose lifts of the equations of Lemma~\ref{lifting:polar}
in $J_N$ and take their limits in $C$. They belong to
$J$ and retain their quadratic restrictions. The derivative
calculation makes their images independent modulo
$\m J+H$. Indeed $\m J$ has relative order at least three,
and combinations of the variations realize every vector
$(0,c)$ in $\ker\lambda\oplus k^u$, killing all tame derivatives. The bound
of Corollary~\ref{lifting:omit} and Nakayama's lemma
now give the stated generation.
\end{proof}

\section{A common component in the framed limit}\label{lifting:bridge}

In the framed limit $C/J$ of Theorem~\ref{lifting:finish}
write $z_\omega\in\varpi\cO^g$ for the relative coordinates of
$\omega=x,y$. We also denote their kernels by $x,y$.

\begin{theorem}\label{lifting:common}
With the choices of Theorem~\ref{lifting:finish},
there is a prime of $C/J$ contained in the kernels of $x$
and $y$. In particular the two points lie on a common
irreducible component of $\Spec (C/J)[1/2]$. The assertion
about a common prime persists on forgetting frames and
mapping to a larger deformation problem.
\end{theorem}

By Lemma~\ref{lifting:lin}, $\operatorname{im}\dT=\ker\ell$ for
\[
  \ell:M^{\pA\sqcup\pB}\to \mathcal W,\qquad
  \ell(X)=\sum_{i\in\pA}\ell_i(X_i),
  \quad \ell_i(C')(\phi)=\tr(\phi(g_i)C') .
\]
The $\ell_i(B_i)$ for the test pairs form a basis of $\mathcal W$.
Fix $V_j=U_j$ on $\pD$. By Theorem~\ref{lifting:finish} the
derivative at $U$ of
\begin{equation}\label{lifting:resvar}
   V\longmapsto
     \left(([(AV)_j,U_j])_{j\in\pD},\mathcal Q(V)\right)
\end{equation}
takes the $\Delta_\ell V$ to a basis of $\ker\lambda\oplus k^u$.

\subsection{Equations for arcs at the two points}
Choose a direct summand $H_1\subset\cO^g$ lifting a
complement to the kernel of $\dT$. Lift each
nonzero $U_j$ to a rank-one idempotent
over $\cO$, using the same letter. The module
$\coset_\cO=\bigoplus_{j\in\pD}[\ms,U_j]$ is a direct
summand, as one sees in bases diagonalizing the
idempotents. If $e_*=1$, lift $\lambda$ by $\widetilde D_\delta$,
choose $C^*\in\coset_\cO$ with lifted functional equal to
one, and let $\Pi$ project along $\cO C^*$ onto its
kernel. If $e_*=0$, take $\Pi$ to be the identity.
Use $\Psi=(\Psi_1,\ldots,\Psi_u)$ throughout.

Take variables $\mathbf y\in H_1$, scalars $b_i$ for
$(i,i')\in\pI$, and a matrix $V_\ell$ and scalar $\gamma_\ell$
for each $\ell\in\pC$. Put $b_{i'}=-b_i$ on the test pairs and
$b_i=0$ elsewhere on $\pA$. At each $\omega$ evaluate $\Rloc$
at that point and introduce a formal parameter $t$ by
\begin{equation}\label{lifting:arc}
       Z=z_\omega+t\left(L_\omega(V)+\sum_{(i,i')\in\pI}
                        b_i B_{i,\omega}\right)+t^2 \mathbf y .
\end{equation}
Write $\Phi_j=(F_j-I)/t$ for $j\in\pB$ after this
substitution. Impose
\begin{align}
 0&=(T_j-I-tV_j)/t^2 && (j\in\pB),\label{lifting:eq:b}\\
 0&=(T_i-I-t b_i(F_i-I))/t^2 &&(i\in\pA),\label{lifting:eq:a}\\
 0&=V_\ell-\gamma_\ell\Phi_\ell &&(\ell\in\pC),\label{lifting:eq:v}\\
 0&=\Pi\left(([\Phi_j,U_j])_{j\in\pD}\right),\label{lifting:eq:d}\\
 0&=\Psi/t^2.\label{lifting:eq:p}
\end{align}
All divisions are integral. Indeed $F_j(\omega)=I$ on $\pB$,
and the constant and linear terms in the numerators divided
by $t^2$ vanish by Proposition~\ref{lifting:sections}. This includes
$\Psi$, since the directions are tangent to the quotient.
We may expand about $z_\omega\in\varpi\cO^g$.

These equations kill $J$. On $\pA$ and $\pC$ each $T_i$ is a
polynomial in $F_i$. On $\pD$ the commutator tuple is
$t^2([\Phi_j,U_j])_j$ and its projection is zero. When $e_*=1$
the coefficient of $C^*$ in Corollary~\ref{lifting:omit} is a
unit, so the remaining coordinate vanishes too.

\subsection{A simple residual solution}

Let $Q_T$ be the homogeneous quadratic tuple in the
relative reduction of $T-I$. Put $h(V)=L_0 V$. The
equations \eqref{lifting:eq:b}--\eqref{lifting:eq:a} reduce modulo
$(\varpi,t)$ to
\begin{equation}\label{lifting:top}
   \dT \mathbf y+Q_T(h(V))-
      \left(b_i\,\dF_i h(V)\right)_{i\in\pA}=0 ,
\end{equation}
where the last tuple is extended by zero on $\pB$.
Indeed all $B_{i,\omega}$ reduce to zero. The other equations reduce to
\begin{equation}\label{lifting:bottom}
  V_\ell-\gamma_\ell(AV)_\ell=0,\qquad
  \Pi\left(([(AV)_j,U_j])_{j\in\pD}\right)=0,\qquad
  \mathcal Q(V)=0 .
\end{equation}
In the last equation the linear term in $\mathbf y$ is zero by
minimality of the relative presentation.

\begin{lemma}\label{lifting:simple}
Equations \eqref{lifting:top}--\eqref{lifting:bottom} have a simple
solution with $V=U$, $\gamma=0$. The solution with
these specified values is unique.
\end{lemma}
\begin{proof}
At $(V,\gamma)=(U,0)$, \eqref{lifting:bottom} holds by
\eqref{lifting:zero}. Its first equations give
$\delta V=\sum_\ell\delta\gamma_\ell\,\Delta_\ell V$.
By \eqref{lifting:resvar} the remaining derivatives on these
variations are invertible. This block is independent of $(\mathbf y,b)$.
Now \eqref{lifting:top} is affine linear in $(\mathbf y,b)$. The $\mathbf y$-map
identifies $H_1\bmod\varpi$ with $\ker\ell$, and applying $\ell$
to the $b$-map gives the basis $-\ell_i(B_i)$ of $\mathcal W$. Here we used \eqref{lifting:W}. Hence the second block is
invertible and the solution is unique.
\end{proof}

\subsection{A common residual arc}
By the formal implicit function theorem the simple solution
$\xi_0$ lifts uniquely at each $\omega$ over $\cO[[t]]$. Thus we
obtain maps $\alpha_\omega:C/J\to\cO[[t]]$ specializing to
$\omega$ at $t=0$. Both substitutions reduce to
$Z=tL_0(V)+t^2\mathbf y$ and the coefficient maps reduce to the
residue map. Since $t$ is a nonzerodivisor in $k[[t]]$, the
divided equations agree there. Uniqueness gives a common
residual arc.

\begin{lemma}\label{lifting:ring}
Let $(R_0,\mathfrak n,k)$ be a complete Noetherian local
domain. Let $D_0=R_0[[t,W_1,\ldots,W_m]]$ and take
$f_1,\ldots,f_r\in D_0$. Suppose two local maps
$D_0/(f_1,\ldots,f_r)\to\cO[[t]]$ carry $t$ to $t$,
carry $R_0$ into $\cO$, and induce the same map to
$k[[t]]$ on reduction, extending the residue map on
$R_0$. Write $\mathfrak L\subset D_0$ for the kernel
of this last map. If
\[
           \operatorname{rank}_{k((t))}
           \left(\frac{\partial f_i}{\partial W_j}
                       \bmod\mathfrak L\right)=r ,
\]
then $(D_0/(f_1,\ldots,f_r))_{\mathfrak L}$ is a
domain. In particular there is a prime below the
kernels of both maps.
\end{lemma}
\begin{proof}
Translate $W$ by lifts in $tR_0[[t]]$ of the common residual
values. Now $\mathfrak L=(\mathfrak n,W)$, and completing first
modulo powers of $(W)$ gives
\[
  \widehat{(D_0)_{\mathfrak L}}=\Lambda[[W]],\qquad
  \Lambda=\widehat{(R_0[[t]])_{\mathfrak n R_0[[t]]}},
  \qquad \Lambda/\m_\Lambda=k((t)).
\]
To see that $\Lambda$ is a domain, normalize $R_0$. Its
normalization $R'_0$ is finite by excellence and local by
completeness. The finite inclusion $R_0[[t]]\subset R'_0[[t]]$
has just one prime above $\mathfrak n R_0[[t]]$, since modulo
the radical it induces $k[[t]]\subset k'[[t]]$ for a finite
residue extension. Localization and completion therefore
embed $\Lambda$ in the completion of a normal excellent local
domain, again a domain.

The indicated minor is a unit. By formal inversion we can
use the $f_i$ in place of the corresponding $r$ variables.
The completed quotient is thus a power series domain over
$\Lambda$. The local quotient embeds in it. Contracting its
zero prime gives the assertion since both kernels lie in
$\mathfrak L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lifting:common}]
Apply Lemma~\ref{lifting:ring} with $R_0=\Rloc$ and variables
$Z,b,(V_\ell,\gamma_\ell)_{\ell\in\pC}$. Translate the last two
groups by lifts of their values at $\xi_0$ to make the arc maps
local. Use \eqref{lifting:eq:b}--\eqref{lifting:eq:p} with
independent $Z$ and denominators cleared, including a factor $t$
in \eqref{lifting:eq:v} and \eqref{lifting:eq:d}. Use coordinates
in $\operatorname{im}\Pi$ for the latter.

After $Z=tL_0(V)+t^2\mathbf y$ the divided Jacobian in
$(\mathbf y,b,V,\gamma)$ is invertible over $k[[t]]$ by
Lemma~\ref{lifting:simple}. Over $k((t))$ clearing denominators
only rescales rows by units. The chain rule therefore gives full
row rank before substitution. In the resulting local domain $t$
is invertible, so the calculation after \eqref{lifting:eq:p}
kills $J$. The zero prime contracts below both arc kernels,
hence below $x,y$. Further contraction gives the last assertion.
\end{proof}

\section{Propagation of support}\label{lifting:supportsection}

For a module of infinite rank, nonvanishing of the fibre
need not persist under specialization. We use finite quotients
to detect a whole component.

\subsection{Finite quotients}
For a Noetherian ring $B$ and a $B$-module $U$ put
\[
  \mathcal S(U)=
  \bigcup_{\substack{U\twoheadrightarrow L\\L\ {\rm finite}}}
              \operatorname{Supp}_B L .
\]
This set is stable under specialization. If $U$ is finite
it equals its usual support. Write
$k(\pp)=\operatorname{Frac}(B/\pp)$ for a prime $\pp$.

\begin{lemma}\label{lifting:finite}
The following hold for arbitrary $B$-modules.
\begin{enumerate}
\item $\pp\in\mathcal S(U)$ if and only if there is a
nonzero map $U\to B/\pp$. In this case
$U\otimes_B k(\pp)\ne0$.
\item Suppose $u_1,\ldots,u_s$ are commuting $B$-linear
endomorphisms of $U$. If each satisfies a monic polynomial
reducing modulo $\pp$ to a power of its variable, then
\[
    \pp\in\mathcal S(U)
      \quad\Longrightarrow\quad
    \pp\in\mathcal S\big(U/\textstyle\sum_i u_iU\big).
\]
\item If $V^{\oplus n}\to U$ has cokernel killed by
$f\notin\pp$, then $\pp\in\mathcal S(U)$ implies
$\pp\in\mathcal S(V)$.
\end{enumerate}
\end{lemma}
\begin{proof}
A finite quotient with nonzero fibre at $\pp$ maps nontrivially to
$k(\pp)$. Clear denominators on generators to obtain
$0\ne h:U\to B/\pp$. Conversely its image is a nonzero ideal
of $B/\pp$, hence a finite quotient with nonzero generic fibre.

In (ii), $hu_i^{d_i}=0$ for the degree $d_i$ of the given
polynomial. Take a monomial $u^\nu$ of maximal degree with
$hu^\nu\ne0$. This map factors through the quotient. In (iii)
the composite with $h$ is nonzero since the image contains
$fU$ and $f\notin\pp$.
\end{proof}

\subsection{Detecting a component}
Suppose now that $(B,\m,k)$ is a complete regular local
ring of dimension $D$. Let $0\le c\le D$ and put $d=D-c$.
Let $I$ be an ideal of $B$. We require
\begin{equation}\label{lifting:predepth}
 \Tor_i^B(U,k)=0\quad(i>c), \qquad
 I\,\mathrm{id}_U\subseteq\bigcap_{a\ge1}\m^a\End_B(U).
\end{equation}
We do not require $\m$-adic separatedness. In the application,
$B=S[[X_1,\ldots,X_c]]$ and $U$ is flat over the regular local
ring $S$. The Koszul complex on parameters of $S$ and the $X_i$
then has homology only in degrees at most $c$, by taking homology
in the parameters first. More generally $H^i_\m(U)=0$ for $i<d$
suffices. Tensor the Koszul complex on regular parameters with
$U$ and the \v Cech complex for $\m$. Localization at any parameter
contracts the Koszul complex, whereas taking \v Cech cohomology
first gives the bound.

\begin{theorem}\label{lifting:propagate}
Suppose \eqref{lifting:predepth} holds and $\mathfrak x\in\mathcal S(U)$.
If every prime between $I$ and $\mathfrak x$ has height at
least $c$, there is a minimal prime $\pp$ of $I$ contained
in $\mathfrak x$ with
\[
       \dim B/\pp=d,\qquad
       \operatorname{Spec}(B/\pp)\subseteq\mathcal S(U).
\]
\end{theorem}
\begin{proof}
For a free resolution $P_\bullet\to U$ put
$N^\bullet=\Hom_B(P_\bullet,B)$. Its terms are flat since
$B$ is Noetherian. For finite $L$, finite presentation gives
$N^\bullet\otimes_B L=\Hom_B(P_\bullet,L)$ even for infinite ranks.
We have
\begin{equation}\label{lifting:dual}
 H^j(N^\bullet)=0\quad (j>c),\qquad
 I H^j(N^\bullet)=0\quad\text{for all }j .
\end{equation}
Indeed, for the injective hull $E$ of $k$, Matlis duality gives
$B=\End_B(E)$, hence
$H^j(N^\bullet)=\Hom_B(\Tor_j^B(U,E),E)$ by adjunction.
For finite length $L$, induction on length gives the Tor bound
with $L$ in place of $k$. If $\m^a L=0$ then
$\m^a\End_B(U)$ acts trivially on these Tor groups, hence so
does $I$. Pass to the filtered union of the finite length
submodules of $E$.

The complex $N^\bullet_{\mathfrak x}$ has nonzero cohomology.
Otherwise tensoring with $k(\mathfrak x)$ would preserve
acyclicity by termwise flatness and finite projective dimension.
But its degree-zero cohomology after tensoring is
$\Hom_B(U,B/\mathfrak x)_{\mathfrak x}\ne0$ by
Lemma~\ref{lifting:finite}, since a nonzero map to the domain
$B/\mathfrak x$ survives localization.

Choose an associated prime $\pp B_{\mathfrak x}$ of the first
nonzero cohomology, say in degree $j$, by taking a maximal
annihilator. By \eqref{lifting:dual}, $I\subseteq\pp$ and $j\le c$.
Over $B_\pp$ this cohomology has nonzero socle. Reducing the
complex by a regular parameter $t$ lowers the first nonzero
degree by one, since multiplication by $t$ is termwise injective
and the new cohomology in degree $j-1$ is $H^j(N^\bullet_\pp)[t]$,
which retains the socle. The reduced terms remain flat over
the quotient. Repeating along a regular system of parameters
and using the absence of negative terms gives
\[
                     c\le\htg\pp\le j\le c .
\]
Thus $\pp$ is minimal over $I$ and $\dim B/\pp=d$.
After the last reduction the nonzero group in degree zero is
$\Hom_B(U,B/\pp)_\pp$. Lemma~\ref{lifting:finite} and specialization
give the result.
\end{proof}

\subsection{Modules of unbounded rank}
We use the flatness argument of \cite[Lemma~4.9(1)--(2)]{NT}.
We give its module formulation since we will take
coinvariants first at only a subset of the auxiliary
places. Let $S'$ be a complete Noetherian local ring and
$\cU$ a nonprincipal ultrafilter. For ideals
$J_n\subseteq\m_{S'}^n$ take finite free modules
$U_n$ over $S'/J_n$ and set
\[
        U=\varprojlim_a\prod_{\cU}U_n/\m_{S'}^a U_n .
\]
\begin{lemma}\label{lifting:flat}
The module $U$ is flat over $S'$ with reductions
the indicated ultraproducts. It is the completion
of a free module, without a bound on the ranks.
\end{lemma}
\begin{proof}
Over $S'/\m_{S'}^a$ the ultraproduct is flat by the equational
criterion. Indeed the relations on each finite list of scalars
have a fixed finite set of generators, and almost all the
modules are free. The same finite generation shows that
reduction commutes with the ultraproduct. Lift a basis modulo
$\m_{S'}$ compatibly. At every finite stage the lifts are a
basis by flatness and nilpotence. Thus $U$ is the completion
of a free module, hence flat with the indicated reductions
by Noetherianity.
\end{proof}

\section{The unframed limit and its local dimensions}\label{lifting:dimensions}

For the ordered sets $Q_N=\pA\sqcup\pB$ of
Theorem~\ref{lifting:finish} and the same ultrafilter form
the unframed limit
\[
   A=\varprojlim_m\prod_{\cU} R_N/\m_{R_N}^{\,m}.
\]
Again write $F_i,T_i$ for the universal matrices and their
limits. Use the same Frobenius lifts throughout, choosing
uniformizers with the corresponding image in the abelianization
under reciprocity. Put
\[
       S_0=\cO[[e_{ij}]],\qquad S_1=\cO[[u_{ij}]]
                \qquad(1\le i\le q,\ 1\le j\le n).
\]
Map $e_{ij}$ to the $j$th elementary symmetric function of the
$u_{i1},\ldots,u_{in}$ in $S_1$ and to the corresponding
characteristic coefficient of $T_i-I_n$ in $R_N$. Let $B$
be a power series ring over $S_0$ with variables for the entries
of $F_i-I_n,T_i-I_n$ and lifts of generators of $R$ over $\cO$.
Then for an ideal $I$ of $B$ we have
\begin{equation}\label{lifting:lim}
     B\twoheadrightarrow R_N,\qquad A=B/I,\qquad
     A/(T_i-I_n:\text{all }i)=R,\qquad [F_i,T_i]=0
                           \ \text{in } A .
\end{equation}
Indeed killing all $T_i-I_n$ in $R_N$ gives $R$, so the maps
from $B$ are surjective by Nakayama's lemma. Modulo each power
of $\m_B$ the kernels are constant on a set in $\cU$.
Taking limits gives the quotient by $I$ as in
\S\ref{lifting:limit}. Adding the entries of $T_i-I_n$
commutes with this construction, and the quotients are identified
by the fixed generators of $R$. The tame relations give the
commutators since the norms tend to one.

Write $\ppx,\ppy$ for the primes at $x,y$ in both $A$ and $B$.
Forgetting frames gives a map $A\to C/J$, since the maps at
finite level are local and hence compatible with truncation.
The framed points lie above $\ppx,\ppy$, which therefore
contain a common prime of $A$ by Theorem~\ref{lifting:common}.

For a subset $J'$ of the ordered set of auxiliary indices put
\[
             f_{J'}=\prod_{i\in J'}
              \disc(\det(Z I_n-F_i))\in B ,
\]
using the matrix variables in $B$. Here $Z$ is only
the characteristic polynomial variable.
By construction $f_{\pA}$ is nonzero at $x,y$,
and $F_j=I_n$ for $j\in\pB$ at both points.

\begin{proposition}\label{lifting:dim}
At either prime $\mathfrak z=\ppx,\ppy$ we have
$\dim A_{\mathfrak z}\le nq$. If equality holds there,
there is just one irreducible component through
$\mathfrak z$, of dimension $1+nq$ in $\Spec A$.
For its minimal prime $P$ there is a prime $\qq$
of $B$ with
\[
         P\subseteq\qq\subseteq\mathfrak z,\qquad
         (T_j-I_n:j\in\pB)\subseteq\qq,\qquad
                                 f_{\pB}\notin\qq ,
\]
using $P$ also for its preimage.
\end{proposition}
\begin{proof}
By Lemma~\ref{lifting:old} and \eqref{lifting:lim} the inertia
derivatives inject the tangent space into the sum of the
centralizers of the $F_i$. Thus its dimension $e$ is at most
$na+n^2b$. The $2n^2b$ derivatives of $(F_j,T_j)_{j\in\pB}$
are independent already on the framed tangent vectors of
Proposition~\ref{lifting:sections}. They remain independent on
the unframed space, since at scalar matrices a change of
representative conjugates the derivatives by a fixed matrix
and infinitesimal conjugation has no effect.

Extend the corresponding entries to cotangent coordinates.
Since the residue and coefficient fields are $E$, the completion
of $A_{\mathfrak z}$ is a quotient of
\begin{equation}\label{lifting:cone}
 E[[v_1,\ldots,v_{e-2n^2b},\ (X_j,Y_j)_{j\in\pB}]]
                           /([X_j,Y_j]:j\in\pB),
\end{equation}
where $X_j,Y_j$ map to $F_j-I_n,T_j-I_n$.
The commuting variety is geometrically irreducible of dimension
$n^2+n$ \cite{Ger}. The product with affine space is a homogeneous
cone, so its reduced completion at the vertex is a domain by
the associated graded ring. Since the nilradical before
completion is nilpotent, \eqref{lifting:cone} has irreducible
support of dimension
$e-2n^2b+(n^2+n)b\le nq$.

Equality forces the quotient to have full support. Faithful
flatness gives uniqueness of the component through $\mathfrak z$,
and catenarity gives dimension $1+nq$ since
$A/\mathfrak z=\cO$. On the reduced cone set every $Y_j=0$.
This leaves the $X_j$ free, and $f_{\pB}$ is nonzero even on
diagonal matrices with independent entries. Contracting the
resulting prime to $B$ gives $\qq$.
\end{proof}

\section{The comparison of levels}\label{lifting:levels}

\subsection{An integral comparison at one place}

We give compatible maps for the comparison of
\cite[Proposition~3.1]{NT}. One discriminant suffices,
independently of the ranks of the spaces of forms.

\begin{lemma}\label{lifting:interpolate}
Let $K$ be a hyperspecial maximal compact subgroup of
$\GL_n$ over a nonarchimedean local field $F_v$, $I$ an Iwahori
subgroup in $K$, and $\mathrm{N}(v)$ the residue cardinality.
Let $M'$ be a smooth representation over a commutative
ring in which $\mathrm{N}(v)=1$. Write $x_1,\ldots,x_n$ for
the commuting translations in the Iwahori algebra.
There are functorial maps
\[
           ((M')^K)^{\oplus n!}
               \longrightarrow (M')^I
               \longrightarrow ((M')^K)^{\oplus n!}
\]
whose composite in either order acts by
$\prod_{j<i}(x_i-x_j)^2$.
\end{lemma}
\begin{proof}
By the Iwahori--Matsumoto relations \cite[\S3]{NT} the algebra
is the group algebra of $\Z^n\rtimes\mathfrak S_n$ with
$\sigma x_j=x_{\sigma(j)}\sigma$. The coset sum
$e=\sum_{\sigma\in\mathfrak S_n}\sigma$ takes $I$-invariants
to $K$-invariants. Define
\[
 G(X,Y)=\prod_{j<i}(Y_i-X_j),\qquad \mathcal V(X)=G(X,X),\qquad
 \mathcal V(X)G(X,Y)=\sum_\alpha Q_\alpha(X)Y^\alpha .
\]
There are $n!$ indices $0\le\alpha_i<i$. Use the maps
\[
        (m_\alpha)_\alpha\longmapsto\sum_\alpha x^\alpha m_\alpha,
        \qquad m\longmapsto(e Q_\alpha(x)m)_\alpha .
\]
With $(\sigma X)_j=X_{\sigma(j)}$ we have
\[
 \sum_\alpha(\sigma X)^\alpha Q_\alpha(\tau X)
   =\mathcal V(\tau X)G(\tau X,\sigma X)
   =\delta_{\sigma,\tau}\mathcal V(X)^2 .
\]
Indeed if $\sigma\ne\tau$ take $j=\tau^{-1}\sigma(i)<i$,
giving a zero factor. For $\sigma=1$ the identity computes
the coefficient of $\tau$ in $\sum_\alpha x^\alpha e Q_\alpha(x)$,
proving the assertion on $I$-invariants. On the copies of
the $K$-invariants the Weyl group acts trivially, so the
composite is the reverse matrix product. It has the same value,
first over $\Q(X)$ and then over $\Z[X]$.
\end{proof}

\subsection{Spaces of algebraic modular forms}

Use the unitary group of \cite[\S4.1]{NT}, definite at infinity
and quasi-split at all finite places since $h$ is even and $F/K$
is unramified at finite places. Transfer the form at $x$ with its
algebraic weight. Use hyperspecial level outside the odd places
in $S$. At these odd places choose level fixing a nonzero vector
and torsion free at one place, so that stabilizers are trivial.

At each auxiliary place also use the Iwahori and the kernel
of its maximal two-power torus quotient \cite[\S4.3]{NT},
called the deeper level. From now on $M$ denotes the old space.
\[
\begin{array}{c@{\qquad}cc}
 \toprule
   &\pA&\pB\\ \midrule
 M&\text{hyperspecial}&\text{hyperspecial}\\
 V_N&\text{deeper}&\text{hyperspecial}\\
 U_N&\text{deeper}&\text{deeper}\\ \bottomrule
\end{array}
\]
Work over $\cO$ and localize at the residual system away from
the places in use. Omitting any further finite set gives the
same summand by Chebotarev and Brauer--Nesbitt. Indeed every
element of a finite Galois quotient on $G_F$ can be tested at
a split prime of $K$ with a chosen prolongation.

\paragraph{The integral Galois action.}
We construct the map from $R_N$ to the localized Hecke algebra
$\mathbf T$ away from the chosen places as in
\cite[proof of Theorem~4.1]{Tho}. For the group and transfer we
use \cite[\S\S4.1--4.2]{NT}, requiring only $2\mid h$ when $n$
is odd. Our hyperspecial space at two embeds in their Iwahori
space compatibly with operators away from two.

By characteristic-zero decomposition $\mathbf T$ is reduced and
finite flat over $\cO$. Each system has a semisimple Galois
representation by unitary base change \cite[\S5]{Lab} as in
\cite[\S4.2]{NT}. Absolute irreducibility of $\br|_{G_F}$ excludes
a proper isobaric sum. The cuspidal transfer is of unitary type,
crystalline at two by spherical level \cite[Theorem~2.1.1(4)]{BLGGT},
and admits the required polarization \cite[Theorem~3.2]{Tho}.

Realize the prolongations integrally with common reduction.
The subring of the product of coefficient rings with common
reduction in $k$ is complete local and contains $\mathbf T$.
All traces on $G_F$ lie in $\mathbf T$ by density of split
Frobenius elements and closedness. Thus \cite[Lemmas~2.4--2.5]{Tho}
give a prolongation over $\mathbf T$ unique up to strict
equivalence. The local conditions descend by the embedding
into the product of characteristic-zero fields.

At each $N$ this defines $B$-actions by \eqref{lifting:lim},
factoring on $V_N$ through the ring for $\pA$ alone and on $M$
through $R$. On $M$ we take the limit of these actions on the
finite quotients $M/\varpi^mM$, using the map $B\to R$ of
\eqref{lifting:lim}. At each stage the level comparisons are
$B$-equivariant by trace generation,
since away from the varying places the traces are Hecke operators
commuting with the local maps. The old space $M$ is finite free
over $\cO$ with $M_{\ppx}\ne0$.

Use $S_{\pA}=\cO[[u_{ij}:i\in\pA]]$ with the $n$
coordinates at each indicated index. Write $\frA_{J'}$
for the ideal of variables at the indices in $J'$.
The $u_{ij}$ act by a diamond generator minus one,
with the generators matched to the given tame
inertia by reciprocity. The elementary symmetric
polynomials agree with the $e_{ij}$-action by
\cite[(4.1) and Lemma~4.4(2)]{NT}. On $V_N$ the $\pB$ diamonds
are taken trivial. Define
\[
  U=\varprojlim_m\prod_{\cU}U_N/\m_{S_1}^m U_N,\qquad
  V=\varprojlim_m\prod_{\cU}V_N/\m_{S_{\pA}}^m V_N .
\]
The following properties hold.
\begin{enumerate}
\item With $d=1+nq$, $\m=\m_B$ we have
\begin{equation}\label{lifting:depth}
 \Tor_i^B(U,k)=0\quad(i>\dim B-d),\qquad
 b'\,\mathrm{id}_U\in\bigcap_m\m^m\End_B(U)
                                  \quad(b'\in I).
\end{equation}
\item There is a $B$-linear map $U\to M$ with nonzero
image at $\ppx$.
\item There are $B$-linear comparisons
\begin{equation}\label{lifting:two}
  V^{\oplus(n!)^b}\longrightarrow U/\frA_{\pB}U,
  \qquad
  M^{\oplus(n!)^a}\longrightarrow V/\frA_{\pA}V
\end{equation}
whose cokernels are killed by $f_{\pB}$ and $f_{\pA}$,
respectively.
\end{enumerate}

\begin{proof}
The deeper spaces are finite free over their diamond group
rings and trace identifies coinvariants with Iwahori forms
\cite[Lemma~4.3]{NT}. Smallness at the fixed odd place suffices.
Localization takes direct summands over local diamond rings.
The defining relations of these rings lie in the $N$th power
of the respective maximal ideals. Thus Lemma~\ref{lifting:flat}
gives completed free modules over $S_1$ and $S_{\pA}$.
Reduction by any subset of the diamond variables commutes
with this construction. Indeed in a completed free module the
coefficients tend to zero, and a family in an ideal of variables
can be divided among the generators by sorting monomials,
preserving this convergence.

Symmetric functions make $S_1$ finite free over $S_0$, so $U$
is flat over $S_0$. The Koszul argument of
\S\ref{lifting:supportsection} gives the Tor bound.
For fixed $m$ and $b'\in I$, write its images in $R_N$ on a set
in $\cU$ as combinations of fixed generators of $\m^m$.
Lift the coefficients to sequences in $B$. Each sequence acts
on $U$ by a $B$-linear endomorphism, since it acts through
$R_N$ at each stage and commutes with the diamonds and reduction.
This gives the second assertion of \eqref{lifting:depth}
without assuming $\m$-adic separatedness.

For (ii) first take all diamond coinvariants by trace,
giving the limit of Iwahori forms. Sum from Iwahori to
hyperspecial level over cosets, without any division.
This gives a map to $M$, since its finite reductions
are finite sets, with the limiting $B$-action via $R$.
The composite on the inclusion of old forms into the
Iwahori spaces is the product of flag indices
\[
        \prod_{v\in Q_N}\prod_{j=1}^n
                              (1+\mathrm{N}(v)+\cdots+\mathrm{N}(v)^{j-1})
                          \longrightarrow (n!)^q .
\]
This is nonzero after inverting two. Surjectivity onto
the Iwahori spaces from the coinvariants proves (ii).

For (iii) work modulo $\varpi^m$ with $N>m+1$, so $\mathrm N(v)=1$
at this precision. Trivial stabilizers identify forms over the
residue rings with the required invariants. In
Lemma~\ref{lifting:interpolate}, $\mathcal V(x)^2$ acts by the
Frobenius discriminant for the uniformizer of
\S\ref{lifting:dimensions}. Indeed \cite[(4.1) and Lemma~4.4(2)]{NT}
identify the translation parameters with the Frobenius roots
up to a common power of $\mathrm N(v)^{1/2}$. The discriminant
has even degree $n(n-1)$, so the factor is an integral power
of $\mathrm N(v)$, hence one at this precision. The identity
before reduction follows from characteristic-zero compatibility
and torsion-freeness.

Compose the local maps over $\pB$, retaining deeper level on
$\pA$. The composite on the Iwahori side is $f_{\pB}$. Both
maps commute with $B$ and the remaining diamonds and are
compatible in $m$. Reducing modulo $\m_{S_{\pA}}^m$, taking
ultraproducts and then inverse limits gives the factorization
of $f_{\pB}$ through $V^{\oplus(n!)^b}$. Repeating over $\pA$
gives the second map, since the finite reductions of $M$ are
constant in the limit.
\end{proof}

\subsection{Removing the places with scalar limiting Frobenius}

\begin{proof}[Proof of Theorem~\ref{lifting:main}]
Put $d=1+nq$ and $c=\dim B-d$. The map in (ii) above
has finite image nonzero at $\ppx$, so
$\ppx\in\mathcal S(U)$. By \eqref{lifting:depth} the module
$U$ satisfies \eqref{lifting:predepth}. Every prime between
$I$ and $\ppx$ has height at least $c$, by
Proposition~\ref{lifting:dim}, catenarity and $\dim B/\ppx=1$.
Theorem~\ref{lifting:propagate} gives a minimal prime $P$ of
$I$ under $\ppx$ with
\[
           \dim B/P=d,\qquad
           \operatorname{Spec}(B/P)\subseteq\mathcal S(U).
\]
In particular $\dim A_{\ppx}=nq$. Proposition~\ref{lifting:dim}
gives uniqueness of the component through $\ppx$. Since
$\ppx$ and $\ppy$ contain a common prime of $A$ by
\S\ref{lifting:dimensions}, we get $P\subseteq\ppy$ and
$\dim A_{\ppy}=nq$ as well.

The discriminant $f_{\pB}$ vanishes at $\ppy$, so we first
remove the level at $\pB$ at the prime $\qq$ supplied by
Proposition~\ref{lifting:dim}. We have $P\subseteq\qq\subseteq\ppy$,
$f_{\pB}\notin\qq$ and $T_j=I_n\bmod\qq$ for $j\in\pB$.
In particular $\qq\in\mathcal S(U)$. Each diamond variable
at $j\in\pB$ satisfies the characteristic polynomial of $T_j-I_n$,
which reduces to $X^n$ modulo $\qq$. Lemma~\ref{lifting:finite}(ii)--(iii)
and the first map in \eqref{lifting:two} give
\[
       \qq\in\mathcal S(U/\frA_{\pB}U)
          \quad\Longrightarrow\quad \qq\in\mathcal S(V).
\]
Specializing gives $\ppy\in\mathcal S(V)$. Here $f_{\pA}$ is
nonzero and the remaining inertia matrices are trivial.
The same argument with the second map in \eqref{lifting:two}
gives $\ppy\in\mathcal S(M)$, so $M_{\ppy}\ne0$ by finiteness.

Thus $y$ occurs on the old space of algebraic modular
forms. Its Galois representation over $F$ is the one
of that automorphic eigensystem by comparison at
split places and Chebotarev. The base change to
$\GL_n$ is cuspidal by irreducibility. It is regular algebraic
of unitary type, as required.
\end{proof}

\section{Induction from a CM extension}\label{ind:criterion}

In the application $n$ denotes the dimension of $Y$. We will
apply Theorem~\ref{lifting:main} in the dimension $r$ of a summand.
Write $M_d=\operatorname{lcm}(1,\ldots,d)$ for the exponent of
the symmetric group on $d$ letters.

\begin{theorem}\label{ind:main}
Let $K_0$ be totally real, $n\ge2$ even, and let
\[
             Y:G_{K_0}\longrightarrow\GSp_n(\bbQ)
                     \qquad\text{have multiplier }\eps^{1-n}.
\]
Suppose the following conditions hold.
\begin{enumerate}
\item $Y$ is finitely ramified, has finite inertia at
every odd place, and is regular potentially crystalline
at the places above two.
\item Its reduction is $\Ind_{G_J}^{G_{K_0}}\bar\chi$,
where $J/K_0$ is a Galois CM extension of degree $n$
with soluble Galois group and cyclic Sylow two-subgroup.
The residual image of $G_J$ contains a matrix $a$
such that $a^{M_n}$ has $n$ distinct eigenvalues.
\item The polarized pair $(Y,\eps^{1-n})$ is automorphic
over a finite totally real Galois extension $T/K_0$.
\end{enumerate}
Then $(Y,\eps^{1-n})$ is automorphic over $K_0$.

More generally, in \textup{(ii)} the cyclic Sylow
hypothesis can be replaced by the two conditions
\[
  \bar\chi^c=\bar\chi^{-1},\qquad
  \text{there is at most one quadratic extension of
  $D$ in $J$}.
\]
Here $c$ is complex conjugation and $D$ is the fixed
field of the stabilizer of any irreducible summand for
the identity component of the algebraic monodromy group
of $Y$. The field $D$ lies in $J$ by
Lemma~\ref{ind:blocks}.
\end{theorem}

In particular any cyclic CM extension is allowed, and a matrix
of prime order $p>n$ with distinct eigenvalues suffices.
We allow self-twists and impose no disjointness condition on $T$.
We use the normalization of \cite[\S2.1]{BLGGT}.

\subsection{The field of the irreducible constituents}

Write $\bar\theta$ for the reduction, $R$ for its field,
$A=\bar\theta(G_J)$ and $G=\Gal(J/K_0)$. The abelian group $A$
has odd order and acts by distinct characters on the inducing
lines by (ii). The action of $G$ on the lines is regular, so the kernel
of $\bar\theta$ lies in $G_J$. Thus $J\subseteq R$,
$\Gal(R/K_0)/A=G$ and $\bar\theta$ is absolutely irreducible.

The alternating form, scaled to have nonzero reduction, remains
perfect. Inversion thus permutes the characters without fixed
points, since a trivial character would give a trivial orbit.
It commutes with the left regular action, so is right
multiplication by an involution. If the Sylow two-subgroup is
cyclic, the central involution $c$ belongs to every Sylow
two-subgroup and is the unique involution in $G$. Thus
$\bar\chi^c=\bar\chi^{-1}$ in this case too.

A representation is strongly irreducible if its restriction
to every open subgroup is absolutely irreducible.

\begin{lemma}\label{ind:blocks}
Let $V$ be a regular Hodge--Tate representation over a
number field, with an absolutely irreducible reduction
having the following form. A normal diagonal subgroup
acts by distinct characters on the $r$ lines, contains
a matrix $a$ with $a^{M_r}$ of simple spectrum,
and the quotient permutes the lines regularly. Denote the field of that quotient by $N$.
Then $V$ is induced from a strongly irreducible
representation over an intermediate field of $N$.
The reduction of each inducing summand consists, on
the diagonal subgroup, of one orbit of lines under
the corresponding subgroup of the quotient.
\end{lemma}
\begin{proof}
The Zariski closure acts irreducibly, so the unipotent radical
of its identity component is trivial by normality and the existence
of invariants. The isotypic summands for the identity component
are transitively permuted and have multiplicity one by regularity
of the weights after finite restriction. Each is strongly
irreducible on its stabilizer, since every open subgroup has
closure containing the identity component.

Replace a stable lattice by the direct sum of its intersections
with the summands. Its reduction remains irreducible. Thus the
permutation of the summands factors through the residual image.
As there are at most $r$ summands, $a^{M_r}$ fixes each. Its
simple spectrum makes every reduced summand a sum of the given
lines. Consequently the diagonal subgroup fixes every summand
and the stabilizer in the quotient acts transitively on its
lines. Induce from this stabilizer.
\end{proof}

Applying the lemma to $Y$ gives
\[
 K_0\subseteq D\subseteq J,\qquad m=[D:K_0],\qquad
 r=[J:D]=n/m,\qquad Y=\Ind_{G_D}^{G_{K_0}} W .
\]
Relabel the inducing character so that the chosen summand contains
its line on reduction. Then $\bar W=\Ind_{G_J}^{G_D}\bar\chi$
is absolutely irreducible. The field $D$ is totally real if
$c\in\Gal(J/D)$ and CM otherwise, in particular CM if $r$ is odd.

A finite group has at most one subgroup of index two precisely
when its largest two-group quotient is cyclic, since a noncyclic
two-group has at least two maximal subgroups. Cyclic Sylow
two-subgroups pass to subgroups and quotients. Hence the quadratic
condition on $J/D$ also follows under the first hypothesis.

\subsection{Automorphy of the summands}\label{ind:orbits}

Since $D/K_0$ need not be Galois we work inside $JT$.
For any intermediate $L$, the constituents of $Y|_{G_L}$ are
the sums over $G_L$-orbits of the summands above. Indeed the
summands remain irreducible over $JT$ with disjoint weights at
each label. Reduction on the adapted lattice identifies the
unique dual partner of each summand by inversion on its lines,
hence by $c$. Thus every constituent is polarized with multiplier
$\eps^{1-n}$. For $L$ totally real the alternating form restricts
to each constituent. For $L$ CM the symmetric form is
$(v,w)\mapsto(v,cw)$ for a complex conjugation lifting $c$.

Call a constituent of dimension $d$ automorphic if a regular
algebraic cusp form $\pi$ realizes its good polynomials in the
$L$-algebraic normalization $\pi^\natural=\pi|\det|^{(1-d)/2}$.
By \cite[Corollary~V.4.2]{Sch} we may attach semisimple Galois
representations before identifying polarizations. Once the
polynomials agree, strong multiplicity one gives
$\pi^c\simeq\pi^\vee\otimes|\det|^{d-n}$, with $\pi^c=\pi$
in the real case. Thus $\pi$ is polarizable and the weights
agree by \cite[Theorem~2.1.1]{BLGGT}. For $d=n$ over $K_0$
this gives the required polarization.

\paragraph{One cyclic step.}
For $L'/L$ cyclic of prime degree $l$ in $JT$, a constituent
$V$ over $L$ is automorphic if and only if all constituents of
$V|_{G_{L'}}$ are automorphic. We use cyclic base change and
automorphic induction \cite[Chapter~III]{AC}, twisting by a
common real power of the norm when unitary normalization is needed.

If restriction is irreducible, Schur's lemma on $G_{L'}$ excludes
a nontrivial self-twist through $\Gal(L'/L)$, so base change
preserves cuspidality. Conversely the form upstairs is invariant
by strong multiplicity one and descends. Regular algebraicity
follows at infinity. Its Galois representation agrees with $V$
over $L'$ by Chebotarev, hence differs from $V$ by a character
of $\Gal(L'/L)$, removed by twisting. This case works between
any totally real or CM fields in a cyclic tower.

Otherwise the orbit description gives $l$ distinct conjugate
constituents. Induction from one gives $V$, so $V$ has a
self-twist of order $l$. If automorphic, its form has the same
self-twist and $\pi^\natural$ base changes to a sum of $l$
conjugate cusp forms. Their infinity types partition the regular
$L$-algebraic type. Their Galois representations sum to
$V|_{G_{L'}}$ by Chebotarev, so each realizes one constituent.
Conversely induce one such $L$-algebraic form. Disjoint weights
give distinct conjugates, hence cuspidality. The infinity types
combine to give the weights of $V$ and the good polynomials
agree. In the original normalization induction from dimension
$d'$ to $d$ thus includes the twist $|\det|^{(d-d')/2}$.

\begin{lemma}\label{ind:descendT}
The representation $Y|_{G_T}$ is irreducible, $T\cap D=K_0$
and $W$ is automorphic over $DT$. If $W$ is automorphic
over $D$, then $Y$ is automorphic over $K_0$.
\end{lemma}
\begin{proof}
Suppose $Y|_{G_T}$ has several constituents. Their transitive
permutation group is a quotient of both $\Gal(T/K_0)$ and $G$,
hence soluble. The last transitive term of its derived series
induces a nontrivial transitive abelian group on the orbits of
its commutator subgroup. This group acts regularly, so an element
of prime order $l$ lifts to $\sigma\in\Gal(T/K_0)$ permuting these
blocks in cycles of length $l$.

The cusp form over $T$ is $\sigma$-invariant by strong multiplicity
one. It descends to a regular algebraic cusp form $\pi'$ over
$T'=T^{\langle\sigma\rangle}$ by
\cite[Theorem~3(1) and the following remark]{CR}.
Its semisimple Galois representation $\rho'$ stays semisimple on
the normal subgroup $G_T$ of finite index. By Chebotarev
$\rho'|_{G_T}\simeq Y|_{G_T}$. Conjugation on $G_T$ determines
the permutation of constituent classes, so the same block cycles
occur among the isotypic spaces of $\rho'|_{G_T}$.

Since $l\mid\operatorname{ord}(\sigma)$, take a character $\omega$
of order $l$ of $\Gal(T/T')$. Each $g$ with $\omega(g)\ne1$
moves every block, so $\tr\rho'(g)=0$. Thus $\rho'$ and
$\rho'\otimes\omega$ have equal traces and are isomorphic.
Strong multiplicity one gives $\pi'\simeq\pi'\otimes\omega$,
contradicting cuspidality over $T$ by \cite[Theorem~3(2)]{CR}.

Hence $G_T$ acts transitively on the summands, so
$[DT:T]=[D:K_0]$ and $T\cap D=K_0$. Apply the cyclic step
up from $T$ to $JT$ and down to $DT$ to obtain automorphy of
$W$ there. Both extensions are soluble Galois. Conversely
automorphy of $W$ over $D$ gives automorphy over $J$ of all
its conjugates, the constituents over $J$. Descend from $J$
to $K_0$ by the cyclic step.
\end{proof}

\subsection{An image test in characteristic zero}

\begin{lemma}\label{ind:dense}
Let $V$ be a strongly irreducible $r$-dimensional
$2$-adic representation of $G_L$ for a number field
$L$. Suppose its residual image contains a matrix
$a$ such that $a^{M_r}$ has $r$ distinct eigenvalues.
On the kernel of the residual representation and the
cyclotomic character, $V$ is absolutely irreducible
and the elements with $r$ distinct eigenvalues are
open dense. The same holds on every open subgroup
of that kernel.
\end{lemma}
\begin{proof}
Let $S$ be the derived group of the identity component of the
Zariski closure. It acts irreducibly since the identity component
does and its centre acts by scalars. Each open subgroup of the
indicated kernel has closure containing $S$. Indeed it contains
the commutators of a sufficiently small open subgroup of $G_L$
on which the reduction is trivial.

Lift $a$ to $g$ in the image. Outer automorphisms of $S$ act
faithfully on the simple roots, of which there are at most
$r-1$ since $S\subset\SL_r$. Thus $g^{M_r}$ acts by an inner
automorphism and lies in the product of $S$ and the scalars
by Schur's lemma. For any $h$ in the kernel, $V(h)g^{M_r}$ has
simple spectrum on reduction. A scalar multiple lies in $V(h)S$,
so the Zariski closure of every open coset meets the simple
spectrum locus. This proves density.
\end{proof}

For $r=1$, $W$ is an algebraic character by its de Rham property.
Class field theory and Lemma~\ref{ind:descendT} finish the proof.
Assume $r\ge2$ henceforth.

\section{Choosing the CM field and the inducing character}\label{ind:field}

\subsection{The two-primary part of the inducing field}
Let $B$ be the maximal totally real subfield of $D$ and put
$B_\infty=B(\zeta_{2^\infty})$. The largest Galois subextension
$J_2$ of $J/B$ of two-power degree contains $D$. It is unchanged
if we replace $J$ by $R$, since $\Gal(R/J)$ has odd order. Put
\[
        Q=\Gal(J_2/B),\qquad P=\Gal(J_2/D).
\]
For $D=B$, $Q=P$ is cyclic by the quadratic condition.
For $D$ CM, $\Gal(J/B)=\Gal(J/D)\times\langle c\rangle$
by centrality of $c$, so $P$ is again cyclic and
$Q=P\times\langle c\rangle$. We put $J_2$ in the cyclotomic
tower by totally real base change while retaining the residual
action over $D$.

\begin{lemma}\label{ind:alignment}
There are a totally real abelian extension $K_1/B$
and a CM quadratic extension $F_1/K_1$ such that
\begin{enumerate}
\item $F_1/B$ is abelian, $F_1\cap R=D$ and
$F_1\subset K_1 B_\infty$.
\item $F_1J$ contains $i=\sqrt{-1}$ and $F_1$ itself
contains $i$ if $r$ is odd.
\item $J_2\subset K_1 B_\infty$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $P=1$ take $F_1=D(i)$ and $K_1=F_1^+$. Then
$F_1=K_1(i)$, and $F_1\cap R=D$ since $J_2=D$.
This includes the case of odd $r$.

Suppose $P\ne1$. Put $\Delta=\Gal(B_\infty/B)=\langle c\rangle
\times\Z_2$ and $Q_0=\Gal(J_2\cap B_\infty/B)$. Choose a
surjection $\gamma:\Delta\to Q$ over $Q_0$ sending $c$ to
complex conjugation $c_Q$. Indeed $Q/\langle c_Q\rangle$
is cyclic. Lift the image of a generator of $\Z_2$ to a
generator modulo $c_Q$. Any lift works if
$Q_0/\langle c_{Q_0}\rangle\ne1$, since these are cyclic
two-groups. Otherwise choose a generator modulo $c_Q$ and
correct its image by $c_Q$ if necessary.

Take $K_1$ fixed by the graph of $\gamma$ in
$\Gal(J_2 B_\infty/B)=Q\times_{Q_0}\Delta$.
This open subgroup contains complex conjugation and projects
isomorphically to $\Delta$. Thus $K_1/B$ is totally real
abelian, $K_1B_\infty=J_2B_\infty$, and restriction to $J_2$
is $\gamma$. Also $R\cap J_2B_\infty=J_2$ by maximality.

If $D$ is CM take $F_1=K_1D$. Then $\gamma^{-1}(P)$ maps onto
$P$, giving $F_1\cap R=D$. As $Q=P\times C_2$ has two independent
quadratic characters, all quadratic characters of $\Delta$
factor through $\gamma$, so $i\in K_1J_2$.

If $D=B$, at most one of the two quadratic characters of
$\Delta$ nontrivial on $c$ factors through the cyclic group $Q$.
Use the character of $K_1(i)$ if it does not factor, and
the other one otherwise. Its kernel maps onto $Q$, so
$F_1\cap R=B$. In the second case $i$ already lies in $K_1J_2$.
\end{proof}

\subsection{Normalizing the multiplier}

Let $\alpha$ be a character on one eigenspace of the
dual Tate module at two of the elliptic curve
$y^2=x^3-x$ over $\Q(i)$. Complex multiplication gives
$\alpha\alpha^c=\eps^{-1}$. The character is potentially
crystalline, unramified away from two and has trivial
reduction, since it is defined over $\Q_2(i)$. Put
\begin{equation}\label{ind:normalize}
 Z=W|_{G_{F_1}}\otimes
 \begin{cases}
       \eps^{(n-r)/2},&r\text{ even},\\
       \alpha^{r-n},&r\text{ odd}.
 \end{cases}
\end{equation}
The reduction is unchanged. The twisting character times its
conjugate is $\eps^{n-r}$ in both cases. The symmetric pairing
therefore gives multiplier $\eps^{1-r}$ on $G_{F_1}$ and
$\eps^{1-r}\eta_1^r$ on $G_{K_1}$, where $\eta_1$ cuts out $F_1$.
Indeed the transfer of a character takes value one at real
conjugations \cite[Lemma~2.2.1]{BLGGT}.

By Lemma~\ref{ind:descendT}, soluble base change from $DT$ and
the algebraic twist, $Z$ is automorphic over $F_1T$. Strong
irreducibility ensures cuspidality throughout, and conjugate
duality gives unitary type by strong multiplicity one.

\begin{lemma}\label{ind:verify}
Let $K$ be a totally real soluble Galois extension of
$B$ containing $K_1$. Suppose $F=KF_1$ satisfies
$F\cap R=D$. Then the residual prolongation of
$Z|_{G_F}$ is absolutely irreducible on $G_F$ and
satisfies \eqref{lifting:scalar} for $F/K$. Moreover
$Z|_{G_F}$ satisfies \textup{(iv)} and \textup{(v)}
of Theorem~\ref{lifting:main}.
\end{lemma}
\begin{proof}
Since $F\cap R=D$, the residual image retains the full action
of $\Gal(R/D)$ on the chosen block, hence is absolutely irreducible.
The restriction of $a$ to the block has $M_r$th power of simple
spectrum since $M_r\mid M_n$.

As $B\subseteq K\cap R\subseteq F\cap R=D$ and $K$ is totally
real, $K\cap R=B$. Hence $KJ_2$ is the largest Galois subextension
of $RK/K$ of two-power degree. By Lemma~\ref{ind:alignment},
$K_\infty=K(\zeta_{2^\infty})$ contains $F$ and $J_2$, so
$RK\cap K_\infty=KJ_2$. The group $\Gal(RK/KJ_2)$ has no
quotient of order two. Otherwise the intersection of its
subgroups of index two would be characteristic and give a larger
two-group quotient of $\Gal(RK/K)$. The residual image on
$G_{K_\infty}$ is a quotient of this group.

At a real conjugation $c$ the residual form on the block is
nonalternating. Indeed $v\mapsto(v,cv)$ is nonzero on each
inducing line since $c$ takes it to its inverse line, paired
perfectly with it. This holds even when $c$ exchanges blocks
by \S\ref{ind:orbits}. The twists in \eqref{ind:normalize} reduce
trivially. Proposition~\ref{lifting:easy} gives \eqref{lifting:scalar}.

Lemma~\ref{ind:dense} gives (v) and enormous image over the
cyclotomic extension even after restriction to $FT$. Since
$FT/F_1T$ is soluble, (iv) follows from \cite[Theorem~5.2]{NT}
and restriction as in \S\ref{lifting:statement}.
\end{proof}

\subsection{The initial local extensions}

By \cite[Lemma~A.2.1]{BLGGT} choose a totally real soluble
Galois extension $L/B$ disjoint from $RF_1$ with the completions
specified below. Put
\[
           K'=K_1L,\qquad F'=F_1L,\qquad N=F'J .
\]
Then $F'\cap R=D$ and $\Gal(N/F')\simeq\Gal(J/D)$ has order $r$.
At each place of $B$ take a common Galois overfield for all
prescriptions above it, and the trivial extension at infinity.

At two include the completions of $RF_1$ and fields of
crystallinity for $Z$. Since $i\in F_1J$ by Lemma~\ref{ind:alignment},
these local fields contain $\Q_2(i)$ and have even absolute
degree. For each dyadic completion $F_{1,v}$ of residue degree
$f_v$, impose at $w\mid v$
\begin{equation}\label{ind:div}
                 M_r\,(2^{f_v}-1)\ \mid\ e(F'_w/F_{1,v})
\end{equation}
by adjoining roots of uniformizers before taking Galois closures.
At odd places ramified in $RF_1/B$ or for $Z$, include the
completions of $RF_1$ and kill the finite inertia of $Z$.

Thus $F'/K'$ and $N/F'$ are unramified at finite places and
split at two. In particular $[K':\Q]$ is even by
\S\ref{lifting:statement}. Over $F'$ the representation $Z$
is crystalline at two and unramified at odd places.

Choose a split odd place of $K'$ and a prolongation $z$ to $F'$
with Frobenius $a\in\Gal(R/D)$ in $RF'/F'$. Indeed $F'\cap R=D$,
so Chebotarev over $K'$ applies to a lift fixing $F'$. Thus $z$
splits completely in $N$ and the residual Frobenius on the block
has simple spectrum. We allow ramification at $z,z^c$.

\subsection{Contacts and the algebraic character}

At each chosen $w$ over two write the labelled weights
of $Z$ as $h_{\tau,1}<\cdots<h_{\tau,r}$ for
$\tau:F'_w\hookrightarrow\bbQ$, and put
\[
 H_{\tau,j}=\sum_{l\le j}h_{\tau,l},\qquad
 H(j)=[F'_w:\Q_2]^{-1}\sum_{\tau\mid w} H_{\tau,j}.
\]
The Newton slopes are the valuations, with $v_2(2)=1$,
of the eigenvalues of $\varphi^{f_w}$ on one unramified
factor of $D_{\cris}$, divided by the absolute residue
degree $f_w$. A contact is a rank $0<j<r$ at which
the sum of the $j$ smallest slopes equals $H(j)$.
Write $\ct$ for the set of contacts. Both polygons
are invariant under further restriction.

\begin{proposition}\label{ind:char}
There is a regular algebraic cuspidal $\pi_0$ of unitary
type over $F'$ of rank $r$, unramified outside $z,z^c$,
whose $2$-adic representation reduces to $\bar W|_{G_{F'}}$.
At every dyadic place it is crystalline with the same
weights and contacts as $Z$.
\end{proposition}
\begin{proof}
We first assign labelled weights to a character $\lambda$ of
$G_N$. Number the $r$ places above each chosen $w$ from $1$ to $r$.
Cut the list of weights at the contacts of $Z$. Within a block
of length $b$ assign the weights to the corresponding places by
cyclic rotation as follows.

Fix an embedding of $F_{1,v}$ and an extension of its residue
embedding to the residue field of $F'_w$. There are
$e=e(F'_w/F_{1,v})$ choices of $\tau$ inducing these data, all
with the same weights. Use each rotation $e/b$ times, possible by
\eqref{ind:div}. Assign complementary weights $r-1-h$ at conjugate
embeddings.

The crystalline characters of these weights reduce trivially
on units. Indeed the algebraic monomial on units has exponents
the negatives of the weights. At each position of the block
their sum over the chosen embeddings is
$-(e/b)\sum_{j\,\text{in the block}} h_{\tau,j}$. This is
independent of the residue extension and divisible by $2^{f_v}-1$
by \eqref{ind:div}. Multiplying over all residue extensions gives
a power of the residue norm to the residue field of $F_{1,v}$
which is trivial. The same holds at the conjugate places.

By Lemma~\ref{ind:alignment} the character $\alpha$
is available on $G_N$. Let $\widehat\chi$ be the
Teichm\"uller lift of $\bar\chi|_{G_N}$. We seek
\[
          \lambda=\alpha^{r-1}\widehat\chi\,\beta,\qquad
          \bar\beta=1,\qquad \beta^c=\beta^{-1}.
\]
At one place of each conjugate dyadic pair prescribe $\beta$
on units by dividing the chosen crystalline character by
$\alpha^{r-1}\widehat\chi$. This has pro-two image since the
residual representation is trivial there. Use the conjugate
inverse at the other place. The identities
$\alpha\alpha^c=\eps^{-1}$ and $\widehat\chi^c=\widehat\chi^{-1}$
give the complementary weights and crystallinity there.

Put $U=\prod_{v\nmid\infty}\cO_{N_v}^{\times}$ and let $N^+$
be the maximal real subfield. Our prescriptions at split pairs
depend only on the ratio of the two components, identified
by $c$. For $x=ab\in U$ with $a\in N^\times$ and
$b\in\af(N^+)^\times$, this ratio is $x/x^c=a/a^c\in\mu(N)$,
a global unit of absolute value one at every embedding.
Cancel the resulting two-power character of $\mu(N)$ at one
pair above $z,z^c$ by a residue character of the ratio. This
is possible since reduction is injective on two-power roots of
unity and the residue group is cyclic. Use trivial characters
at all other odd places.

Thus we can extend trivially across $N^\times\af(N^+)^\times$.
The resulting subgroup has finite index by class group finiteness.
Extend to $\af(N)^\times$ with values in $1+\m_{\bbQ}$, which
is divisible by Hensel's lemma for odd powers and by reduction
of roots for powers of two. Only finitely many new values are
needed, so the extension is continuous over a finite coefficient
field. Class field theory gives $\beta$, with $\beta\beta^c=1$
since it kills norms. Local algebraicity gives an algebraic
Hecke character \cite[Appendix~A.2]{BLGGT}.

Now $\lambda\lambda^c=\eps^{1-r}$ and $\bar\lambda=\bar\chi|_{G_N}$.
Induce along a cyclic
tower and twist by $|\det|^{(r-1)/2}$ as in \S\ref{ind:orbits}.
At each step the conjugate inductions have disjoint sets of
characters over $N$ already on reduction, giving cuspidality.
The twist gives conjugate self-duality, and the prescribed
weights give regular algebraicity. Comparison at good places
identifies the representation with $\Ind_{G_N}^{G_{F'}}\lambda$.

At $w$ this is a sum of crystalline characters with unramified
smooth parameters. Each slope is the mean of the corresponding
labelled weights. The rotations therefore give the chords of
the averaged Hodge polygon between successive contacts and
endpoints. Strict increase of its slopes excludes further
contacts. Duality handles conjugate places.
\end{proof}

\section{A congruence preserving the dyadic components}\label{ind:congruence}

\subsection{Integral Hecke operators at two}
We change the level at odd places while preserving the contacts
at two. Use the definite unitary group for $F'/K'$ in $r$
variables as in \S\ref{lifting:levels} and
\cite[\S\S4.1--4.2]{NT}. At a chosen split dyadic place
write $K_w=\GL_r(\cO_{F'_w})$, let $\varpi_w$ be a
uniformizer, $e_w,f_w$ the absolute ramification index
and residue degree, and $\mathrm{N}(w)=2^{f_w}$. At $\tau\mid w$
let the increasing weights be $h_{\tau,1}<\cdots<h_{\tau,r}$.
Use the algebraic coefficient representation of highest weight
\[
             (h_{\tau,r}-(r-1),\ldots,h_{\tau,2}-1,h_{\tau,1})
\]
with a highest weight lattice. Set
$H_{\tau,d}=\sum_{j=1}^d h_{\tau,j}$.

\begin{lemma}\label{ind:U}
For spherical level at $w$ the operators
\[
 \mathcal U_{w,d}=
 \left(\prod_{\tau\mid w}
       \tau(\varpi_w)^{-H_{\tau,d}+\binom d2}\right)
 [K_w\diag(\varpi_w I_d,I_{r-d})K_w],
                    \qquad 0<d<r ,
\]
act integrally. On a characteristic-zero eigensystem with
associated crystalline representation $V$ at $w$ the
eigenvalue of $\mathcal U_{w,d}$ is a unit if and only if
$d\in\ct(V)$, using the averaged Hodge polygon. Thus a
congruence for these operators preserves the entire
contact set.
\end{lemma}
\begin{proof}
A representative $g$ of a right coset acts in the
function model by $f(x)\mapsto g f(xg)$, where the first
$g$ acts on the algebraic coefficient. The two compact
factors preserve the lattice. On each torus weight the
sum of the first $d$ entries is at least the sum of the
last $d$ entries of the highest weight. This follows
by Weyl symmetry and dominance. The latter sum is
$H_{\tau,d}-\binom d2$, so the displayed normalization
is integral, including for negative weights. Here one
can take a tensor product of integral Weyl lattices,
each graded by its torus weights. Reduction of the scaled
coset sum is functorial in the smooth factors at other places.

Let $E_d$ be the $d$-th elementary symmetric function of the
eigenvalues of $\varphi^{f_w}$ on one unramified factor
of $D_{\cris}(V)$. Write $\lambda_{w,d}$ for the eigenvalue
of $\mathcal U_{w,d}$. The unscaled eigenvalue is
$\mathrm{N}(w)^{-\binom d2}E_d$. Indeed the spherical Satake formula
contributes $\mathrm{N}(w)^{d(r-d)/2}$ and local compatibility with
$\RC(\pi_w|\det|^{(1-r)/2})$ contributes
$\mathrm{N}(w)^{d(r-1)/2}$ to $E_d$, using geometric Frobenius.
Consequently
\[
       v_2(\lambda_{w,d})
        = v_2(E_d)-\frac{1}{e_w}\sum_{\tau\mid w} H_{\tau,d}
        \ \ge\ f_w\bigl(N_V(d)-H(d)\bigr)\ \ge\ 0 ,
\]
where $H(d)$ and $N_V(d)$ are the Hodge and Newton
ordinates. The second inequality is weak admissibility.
If equality of the polygons holds at $d$, the strict
increase of the averaged Hodge slopes forces a strict
Newton break there by the bounds at $d-1,d+1$. Thus
there is a unique least-valuation term in $E_d$, and
the first inequality is an equality. Conversely a unit
forces both inequalities to be equalities.
\end{proof}

\subsection{One distinguished inertia line}

A quadratic character suffices at each auxiliary place, even
when the residue group has order twice an odd number. The
following local calculation also rules out monodromy on the
subspace of dimension $r-1$ where inertia acts trivially.

\begin{lemma}\label{ind:type}
Let $L_0$ be a nonarchimedean local field of odd residue
characteristic. Let $P$ be the standard parabolic of type
$(1,r-1)$ in $\GL_r$ and
$\mathcal P$ the inverse image of the corresponding
residue parabolic in $\GL_r(\cO_{L_0})$. Let $\xi$
be a nontrivial quadratic character of the multiplicative
residue group, inflated to $\mathcal P$ by the first
diagonal block. If an irreducible smooth complex
representation contains this character, its local
parameter has zero monodromy and inertia
$\xi\oplus1^{\oplus(r-1)}$.
\end{lemma}
\begin{proof}
Write $\pi$ for the representation, $\cO_0$ for the integers of
$L_0$, and $e_\xi$ for the projection onto the $\xi$-space of
$\mathcal P$. We first show that a nonzero vector $v$ in this
space survives in the Jacquet module for $P$. Write $n(x)$ for
the upper unipotent matrix with first row $(1,x)$. We claim
\[
                 e_\xi\pi(n(x))v=0\qquad (x\notin\cO_0^{r-1}).
\]
By a change in $\GL_{r-1}(\cO_0)$ take $x=(a,0,\ldots,0)$ with
$a^{-1}$ in the maximal ideal. Choose a unit $z$ with $\xi(z)=-1$.
In the first two coordinates we have
\[
 \begin{pmatrix}1&a\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\(z-1)/a&z\end{pmatrix}
 \begin{pmatrix}1&-a\\0&1\end{pmatrix}
   =\begin{pmatrix}z&0\\(z-1)/a&1\end{pmatrix}.
\]
The middle matrix fixes $v$, whereas its conjugate has character
$-1$. This proves the claim. Consequently the integral of
$\pi(n(x))v$ over any compact open subgroup containing
$\cO_0^{r-1}$ projects to $v$, with the latter subgroup of volume
one. A vector killed in the Jacquet module averages to zero over
every sufficiently large such subgroup, proving the assertion.

In the normalized Jacquet module the $\xi$-part for the units
of the first factor is a nonzero summand by centrality.
By finite length \cite[Proposition~1.4]{Zelev} take an irreducible
quotient $\xi'\boxtimes\pi_1$. Frobenius reciprocity embeds $\pi$
in its normalized induction. The double cosets in
$P\backslash\GL_r(L_0)/\mathcal P$ are represented by $1$ and
$(12)$, by reduction to lines. At $(12)$ the left action of
$\diag(z,1,\ldots,1)$ and the right action of its conjugate have
opposite signs. Thus the function representing $v$ vanishes
there and its value at $1$ is a nonzero spherical vector for
$\pi_1$. The cuspidal support of $\pi_1$ is unramified, so the
singleton $\xi'$ is unlinked with every segment. The induction
is irreducible by \cite[Proposition~8.5]{Zelev}. Local Langlands
compatibility with normalized induction gives the assertion.
\end{proof}

\begin{proposition}\label{ind:compare}
Over $F'$ there is a regular algebraic cuspidal
representation $\pi$ of unitary type such that
$X_0=r_{2,\iota}(\pi)$ satisfies the following.
\begin{enumerate}
\item It reduces to $\bar W|_{G_{F'}}$ and is
strongly irreducible.
\item It has finite inertia at all odd places.
\item At the dyadic places $\pi$ is spherical and
$X_0$ is crystalline with the same weights and contacts
as $Z$.
\end{enumerate}
\end{proposition}
\begin{proof}
Choose elements of $\Gamma=\Gal(N/F')$ generating it even after
independent conjugation. Representatives of all nonidentity
classes suffice, since for any proper subgroup $U$ its conjugates
cover at most $1+[\Gamma:U](|U|-1)<|\Gamma|$ elements.
For cyclic $\Gamma$ one generator suffices. For each element
choose a distinct split odd place $v$ of $K'$ away from $z$ and
a place $w_v$ of $F'$ above it with that Frobenius in $N/F'$,
by Chebotarev in $N/K'$.

Descend $\pi_0$ to the definite unitary group as in
\cite[\S4.1]{NT} using \cite[\S5]{Lab}. Take principal congruence
level at $z$ deep enough for a fixed vector and trivial stabilizers,
the parahoric $\mathcal P$ of Lemma~\ref{ind:type} at each $w_v$,
and hyperspecial level elsewhere.

At all $w_v$ replace the trivial character by $\xi$.
The spaces of forms have identical reductions with the good
Hecke operators and the dyadic operators of Lemma~\ref{ind:U}.
Indeed the characters agree on reduction, and evaluation at
double coset representatives gives direct sums of the coefficient
lattice by triviality of stabilizers. The integral dyadic
normalizations are unchanged. A primitive eigenvector for
$\pi_0$ reduces nontrivially, so \cite[Lemme~6.11]{DS} lifts
the resulting eigensystem to characteristic zero on the new
space, whose Hecke algebra is finite and torsion-free.

As in \S\ref{lifting:levels}, comparison at split places gives
residual semisimplification $\bar W|_{G_{F'}}$, whose irreducibility
excludes a proper isobaric sum in the transfer. Here one can
work at the kernel of each parahoric character. Spherical level
at two gives crystallinity. Lemma~\ref{ind:U} preserves the contacts
at the chosen places, hence also at their conjugates by duality.

At $w_v$, Lemma~\ref{ind:type} gives finite inertia and a unique
$\xi$-line. At $z$ nonzero monodromy would give two Frobenius
eigenvalues in ratio $\mathrm N(z)^{\pm1}$. These would coincide
on reduction since $\mathrm N(z)$ is odd, contrary to our choice
of $a$. Duality handles the conjugate places. Elsewhere away
from two the representation is unramified.

By Lemma~\ref{ind:blocks} the summands for the identity component
form a transitive $\Gamma$-set. At each $w_v$ inertia fixes
every summand since $N/F'$ is unramified. The unique $\xi$-line
therefore lies in one summand. Frobenius preserves that line,
hence fixes the summand. Each chosen element is thus conjugate
into the stabilizer of any fixed summand. By construction this
stabilizer is $\Gamma$, proving strong irreducibility.
\end{proof}

\section{Soluble descent and examples}\label{ind:conclusion}

\subsection{The final comparison}
\begin{proof}[Conclusion of the proof of Theorem~\ref{ind:main}]
By Proposition~\ref{ind:compare}, $X_0$ and $Z|_{G_{F'}}$ have
isomorphic reductions and the same labelled weights and contacts
at every chosen dyadic place. Fix a global residual identification.

For fixed labelled weights the contact set is constant on each
geometric component of the framed crystalline lifting ring
\cite[Proposition~2.3]{DF}. We use the converse after base change.
By \cite[Theorem~1.2 and \S2.1]{DF}, after a finite extension at
each such place both representations are crystalline with trivial
reduction and lie on a common geometric irreducible component of the generic
fibre of the framed crystalline lifting ring for the pulled-back
weights. We may enlarge the extensions
to accommodate the fixed lattices and bases. Further restriction
preserves the component condition
\cite[\S1.4, properties (1) and (4)]{BLGGT}.

At odd places kill the remaining finite inertia of $X_0$.
Realize common local Galois overfields by a totally real soluble
Galois extension $L'/B$ disjoint from $F'R$ using
\cite[Lemma~A.2.1]{BLGGT}. Put $K=K'L'$, $F=F'L'$ and
$X=X_0|_{G_F}$. Then $F\cap R=D$ and $F/K$ is unramified
at finite places and split above two. Strong irreducibility keeps
the base change of $\pi$ cuspidal. It is unramified at all finite
places by local compatibility.

Apply Theorem~\ref{lifting:main} to $X$ and $Z|_{G_F}$ with $S$
the dyadic places. Lemma~\ref{ind:verify} gives
\eqref{lifting:scalar}, (iv) and (v) for $Z|_{G_F}$.
Lemma~\ref{ind:dense} gives (v) for $X$ using the same residual
matrix. The absolutely irreducible reduction identifies the
prolongations by \S\ref{lifting:problems}. Thus $Z|_{G_F}$ is
automorphic. Undo \eqref{ind:normalize} and descend $W$ along
the soluble Galois extension $F/D$ by strong irreducibility
and \S\ref{ind:orbits}. Lemma~\ref{ind:descendT} finishes the proof.
\end{proof}

\subsection{The spectral condition for general inducing fields}

For any $J$ in Theorem~\ref{ind:main}(ii) and prime $p>n$, take
a place split completely in the normal closure over $K_0$ of
$J(\zeta_p,\sqrt[p]{\cO_J^\times})$. Identify the residue fields
with that of the base. At one prime of each conjugate pair
prescribe, successively, the powers $1,\ldots,n/2$ of a fixed
residue character of order $p$. Their product kills global units
and extends to a ray class character of $p$-power order by
divisibility of the $p$-primary subgroup of $\bF_2^\times$.
Dividing by its conjugate gives exponents $\pm1,\ldots,\pm n/2$.
Thus a tame generator has $n$ distinct eigenvalues of order $p$.
The induction is absolutely irreducible and self-dual. Its pairing
is symmetric by Schur's lemma in characteristic two and alternating
since it pairs distinct inverse lines.

\paragraph{Noncyclic Sylow two-subgroup.}
The polynomial $x^4-x^3-7x^2+2x+9$ has signs $+,-,+,+,-,+$
at $-2,-3/2,-1,1,2,3$, hence four real roots and no integral root.
Modulo two it factors as $(x+1)(x^3+x+1)$, proving irreducibility
over $\Q$ and giving a three-cycle. Its discriminant $163^2$
therefore gives Galois group $A_4$. For its splitting field $M$,
$J=M(i)$ has group $C_2\times A_4$, Sylow two-subgroup $C_2^3$
and a unique quadratic subfield since $A_4^{\rm ab}=C_3$.

With $p=29$ this gives residual data in rank $24$. The criterion
applies for $D=\Q$ or stabilizer $C_2\times C_3$, in which case
$D$ is a real quartic without a quadratic subfield. For $D=\Q$
two places suffice in Proposition~\ref{ind:compare}. Take complex
conjugation times a three-cycle, and a double transposition.
After independent conjugations the first generates $C_2$ and
a three-cycle, whose action on the second generates the Klein
four-group. We assert existence only of the residual data.

\subsection{Residual images in several ranks}

\begin{corollary}\label{ind:primes}
Let $p$ be any odd prime, $n=p-1$, and take the
sum-zero subrepresentation in characteristic two of
the permutation representation on the roots of $X^p-2$.
Every lift over $\Q$ satisfying the symplectic,
local and potential automorphy conditions of
Theorem~\ref{ind:main} is automorphic.
\end{corollary}
\begin{proof}
The binomial remains Eisenstein at two over $\Q(\zeta_p)$, so
the splitting field has group $C_p\rtimes C_{p-1}$. On the sum-zero
space the dot product is perfect alternating. The $p-1$ nontrivial
translation characters occur once each and form a single orbit.
Thus the representation is induced from any one of them over
$\Q(\zeta_p)$, giving (ii).
\end{proof}

For $p=7$ and $D=\Q$ we have $J_2=\Q(\sqrt{-7})$. Taking
$\gamma$ in Lemma~\ref{ind:alignment} to cut out $\Q(\sqrt{-2})$
gives $K_1=\Q(\sqrt{14})$ and $F_1=K_1(i)$. For $p=11$ this
gives $K_1=\Q(\sqrt{22})$. The rank ten criterion also applies
to $C_{33}\rtimes C_{10}$ over $J=\Q(\zeta_{11})$ with action
by squaring. A faithful inducing character still has ten
distinct conjugates on $C_{11}$.

For $n=2^b$, $b\ge2$, take $J=\Q(\zeta_{4n}-\zeta_{4n}^{-1})$.
The stabilizer is $\{1,2n-1\}$, whereas three has order $n$
modulo $4n$ and its powers are $1,3$ modulo eight. Thus $J$ is
cyclic CM of degree $n$ and three is inert. Any odd prime
$p\mid 3^{n/2}+1$ satisfies $\operatorname{ord}_p(3)=n$, so $p>n$.

For a unit $u$, the root of unity $u/u^c$ has order prime to $p$
since $J$ is unramified at $p$. Its reduction at three is
$u^{1-3^{n/2}}$, so the unit image has trivial $p$-part.
Extend an order $p$ residue character to a ray class character
of $p$-power order modulo $(3)$. Let $S$ act by pullback under
arithmetic Frobenius at three and let $\lambda\in\Z_p$ lift
$3\bmod p$ by Teichm\"uller. In additive notation apply
$n^{-1}\sum_{j=0}^{n-1}\lambda^{-j}S^j$. This fixes the restriction
to inertia since Frobenius acts by cubing. The resulting
$\bar\chi$ satisfies $\bar\chi^c=\bar\chi^{-1}$ since
$\lambda^{n/2}=-1$. It kills the $n$th power of a Frobenius
lift, fixed by conjugation by that lift, since $\lambda-1$ is a
unit. Thus in a cyclically permuted basis the form pairing opposite
lines is invariant alternating. Inertia has order $p$ and distinct
eigenvalues. For $n=8$ take $p=41$.

\paragraph{The case of dimension four.}
For $J=\Q(\zeta_{16}-\zeta_{16}^{-1})$ and $p=5$ the polynomial
$X^4+4X^2+2$ has discriminant $2^{11}$, giving Minkowski bound
at most $(4/\pi)^2(4!/4^4)\sqrt{2^{11}}<7$. Both $3$ and $5$
are inert, and the generator has norm $2$, so the class number
is one. Thus the ray character has order five and conductor
$(3)$. Its induction has image $C_5\rtimes C_4$ with action
by cubing. Inertia at three gives the spectral condition since
$5\nmid M_4=12$. All lifting assertions require (i) and (iii)
of Theorem~\ref{ind:main}.

\Needspace{8\baselineskip}
\section*{Use of artificial intelligence}
The authors used ChatGPT in the development of the mathematical
arguments and in the preparation and revision of the manuscript.
Claude was used as an external reviewer to examine the proofs
and suggest improvements. The authors take full responsibility
for the content of the paper.

\Needspace{15\baselineskip}

\end{document}